\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{{\mathbb R}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Tr}{Tr}
\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bbE}{\mathbb E}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\re}{\operatorname{Re}}
\DeclareMathOperator{\Ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\hypersetup{pdftitle={Universal Gaussian replacement and quantum Brascamp--Lieb inequalities},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Universal Gaussian replacement\\and quantum Brascamp--Lieb inequalities\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.1, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We answer the question on symplectic marginals posed by Michael
Walter at the 2021 International Congress on Mathematical Physics.
For arbitrary positive weights, pairs of subspaces characterize
finiteness of the Brascamp--Lieb constant. Its sharp value is the
Gaussian infimum. Every finite-energy bosonic state has a Gaussian
replacement of equal entropy and no larger covariance that never
increases output entropy under any Gaussian channel or measurement.
The assignment can be Borel, multiplicative on products and
equivariant under Gaussian unitaries.
We also determine the classical capacity
of compact compound families of Gaussian channels. The proof uses
sharp relative entropy comparisons for independent inputs, with
distinct matrix criteria in the presence and absence of quantum
memory. The replacement theorem extends to hybrid systems.

\section{Gaussian replacement}\label{s:first}

A beam splitter, an amplifier and a position measurement can act
on the same input in separate experiments. A state minimizing one
output entropy may be a poor choice for another. We give a common
comparison state that can be chosen before any of the experiments.

Write $S$ for von Neumann entropy and $V_\rho$ for the centered
covariance of finitely many bosonic modes. Finite energy means finite
second moments. At an output of $\Phi$, use $S_\Phi=S$ for a quantum
system and differential entropy for real data, omitting deterministic
coordinates. All logarithms are natural.

\begin{theorem}[Universal Gaussian replacement]\label{t:universal}
One can assign to every finite-energy state $\rho$ a Gaussian state
$\Gamma(\rho)$ with the same first moments and
\begin{equation}\label{e:replacement}
      S(\Gamma(\rho))=S(\rho),\qquad V_{\Gamma(\rho)}\preceq V_\rho .
\end{equation}
For every finite list of such states, allowing repetition, and
every Gaussian channel or measurement $\Phi$ on their product,
\begin{equation}\label{e:common}
  S_\Phi\!\left(\Phi\!\left(\bigotimes_i\Gamma(\rho_i)\right)\right)
  \le S_\Phi\!\left(\Phi\!\left(\bigotimes_i\rho_i\right)\right).
\end{equation}
The assignment fixes every Gaussian state.
\end{theorem}

In particular, a pure state has a single pure Gaussian replacement
which works for every symplectic subsystem.
Theorem~\ref{t:equivariance} gives a Borel choice that commutes with
Gaussian unitaries and preserves products. An ensemble version,
Lemma~\ref{lem:family}, uses a single Gaussian in place of a whole
random family and compares average entropies.

The direction of the covariance inequality in \eqref{e:replacement}
is important. At equal covariance a Gaussian maximizes entropy.
Here we keep entropy fixed and have the freedom to decrease covariance.
The theorem allows upper bounds on any collection of directional
variances, including matrix constraints $V_{\rho_i}\preceq W_i$.
It also allows arbitrary entanglement among the modes of each
$\rho_i$. Independence refers to the division into the input
states in \eqref{e:common}.

For a concrete consequence, fix the energy available to a sender.
Each member of a family of possible channels may favor a different
input. Nevertheless any code using entanglement across transmissions
is bounded, simultaneously for the whole family, by the information
of one pure Gaussian ensemble used independently. We obtain the exact
capacity in Theorem~\ref{t:compound}. Theorem~\ref{t:hybrid} extends
the common comparison to operations which retain quantum systems
alongside real measurement outcomes.

\section{Unbalanced quantum Brascamp--Lieb inequalities}
\label{s:opening}

A system of $d$ bosonic modes admits many decompositions into subsystems. Apply a real symplectic change of coordinates and retain $e$ modes. Write $\rho_B$ for the resulting state, where $B$ consists of the $2e$ retained rows of the change of coordinates.
For finitely many such maps $B_j$ and numbers $c_j>0$, when does
\begin{equation}\label{e:basic}
             \sum_j c_j S(\rho_{B_j})\ \ge\ S(\rho)+C
\end{equation}
hold with a finite constant $C$, and what is the best constant?
In one of the six invited talks in the Quantum Information session of the
\href{https://www.iamp.org/}{triennial International Congress on Mathematical Physics}
in 2021, Walter \cite[slide~11]{Walter} asked when \eqref{e:basic} holds.
De Palma and Trevisan \cite[Theorem~1]{DPT} determined the constant under the balance condition
\begin{equation}\label{e:balance}
                         \sum_j c_j e_j=d .
\end{equation}
In their setting one can even condition on a common quantum memory. We first address \eqref{e:basic} without memory, for arbitrary positive weights.

Write $J$ for the standard complex structure in the real quadrature coordinates. Thus $J^T=-J$, $J^2=-I$ and $B_j J B_j^T=J_j$ is the corresponding matrix on the $j$th output. For a subspace $L$ put
\[
               F_j(L)=\{w:B_j^T w\in L\}.
\]

\begin{theorem}\label{t:opening}
The optimal constant in \eqref{e:basic} is the infimum over centered Gaussian states.
It is finite exactly when every pair of real subspaces
\begin{equation}\label{e:pair}
                   JL\ \subseteq\ U\ \subseteq\ L^\perp
\end{equation}
satisfies
\begin{equation}\label{e:basicrank}
      \sum_j c_j\big(\dim B_j U-\dim F_j(L)\big)
                        \ \ge\ \dim U-\dim L .
\end{equation}
If all the tests other than $U=L=0$ are strict, a Gaussian state attains the optimal constant. No moment assumption is needed in the inequality. With finite $C$, finiteness of all the output entropies implies finiteness of the input entropy.
\end{theorem}

The case $L=0$ is the usual dimension test. Under \eqref{e:balance} this test alone suffices. Indeed
\[
       \dim F_j(L)=2e_j-\dim B_j L^\perp .
\]
Use the dimension test first on $U$ and then on $L^\perp$. The condition at $U=\R^{2d}$ also shows why a smaller weighted output dimension always gives infimum $-\infty$.

\subsection{Three one-mode marginals of two modes}\label{s:example}
Above balance, even injectivity of the stacked map at unit weights can be misleading. From two modes retain the following pairs, in three separate experiments.
\[
       (Q_1,P_1),\qquad(Q_1,P_1+Q_2),\qquad(Q_1,P_1+P_2).
\]
Each pair is canonical. Together the three maps have rank four. Thus the sum of the three image dimensions of any subspace is at least its dimension.
Nevertheless the sum of the three entropies can stay bounded as $S(\rho)$ tends to infinity.

To see this, use independent centered Gaussian states with covariances
\[
       \tfrac12\diag(t^{-1},t),\qquad
       \tfrac12\diag(t,t),\qquad t\ge1 .
\]
The output determinants are $1/4,1/2,1/2$, whereas the second mode has entropy tending to infinity. Here $L$ is the $Q_1$ axis and $U=L^\perp$. Each image of $U$ has dimension one and each $F_j(L)$ has dimension one, giving $0$ on the left of \eqref{e:basicrank} and $2$ on the right.
Squeezing the common coordinate hides the entropy of the second mode from all three marginal estimates. Theorem~\ref{t:opening} says that tests of this type, including $L=0$, detect every divergence.

\subsection{Conditioning on a common memory}

In the conditional version of \eqref{e:basic}, replace $S(\rho)$ by
$S(A|M)$ and $S(\rho_{B_j})$ by $S(B_j|M)$ for an arbitrary quantum
memory $M$. In the finite-energy setting of \cite{DPT}, with finite
memory entropy, balance is then necessary. Taking the input covariance
$tI$ and a trivial memory rules out $\sum_j c_j e_j<d$. For the other
direction purify the same Gaussian input into $M$. Complete each $B_j$
to a symplectic matrix, and denote its complementary system by $D_j$.
Purity gives
\[
  S(A|M)=-S(A),\qquad S(B_j|M)=S(D_j)-S(A).
\]
As $t\to\infty$, $S(A)=d\log t+O(1)$ and
$S(D_j)=(d-e_j)\log t+O(1)$, since the covariance on $D_j$ is
$t$ times a fixed positive matrix. Thus $\sum_j c_j e_j>d$ is
impossible as well. Under balance \cite[Theorem~1]{DPT} gives
the classical constant with or without memory. The same balance argument includes noiseless commuting
quadrature measurements. Count a real outcome of dimension $r$ as
$r/2$ modes. After an invertible change of its coordinates and a
passive input transformation the measurement reads $r$ positions.
Indeed the orthonormalized rows span an isotropic space and extend,
together with their conjugate vectors, to an orthonormal symplectic
basis. At covariance $tI$ its entropy is $(r/2)\log t+O(1)$.
Purify the modes separately. Measuring these positions leaves their
$r$ partners pure, reducing the memory entropy by $r\log t+O(1)$
and giving conditional entropy $-(r/2)\log t+O(1)$.

A different question arises for comparisons to \emph{fixed}
Gaussian references.
Section~\ref{s:memory} determines exactly how the matrix criterion
for such comparisons changes when quantum memories are retained.

\subsection{Earlier inequalities and proof strategy}

Anantharam, Jog and Nair \cite[Theorems~3 and 4]{AJN} established
Gaussian extremality and a dimension criterion for linear images of
independent classical vectors. In the quantum problem the constraint
$V+iJ/2\succeq0$ allows expansion paired with squeezing. It is this
pairing that leads to the second subspace in \eqref{e:pair}.
For geometric quantum data Berta, Sutter and Walter
\cite[Proposition~3.4]{BST} proved the entropy and exponential
inequalities with moment assumptions. We treat both forms without
these assumptions in Sections~\ref{s:filter} and~\ref{s:analytic}.

At a beam splitter, the sharp entropy bound at prescribed input
entropies is the entropy photon-number inequality proved for finite
energy by OpenAI \cite{OpenAI} and extended by Shunia \cite{Shunia}.
Li \cite{Li} obtains both the beam splitter and amplifier bounds
through sharp Young inequalities. For two conjugate measurements see
\cite{Position}. Our argument uses the four-weight interpolation
theorem of \cite{OpenAI} and develops the variational approach of
Gao and Adesso \cite[Proposition~2 and Appendix~C]{GA}. They prove
a relative entropy bound for one joint input and a Gaussian unitary
followed by a partial trace, under a strictly positive quadratic
condition. Their Theorem~6 determines the energy-constrained classical
capacity of a single Gaussian channel. Their subsequent work
\cite[Corollary~2]{GA2} establishes Gaussian minimum output
R\'enyi entropy at every order from one to infinity for one Gaussian
channel without input constraints.

Here the central comparison involves independent inputs and a
weighted sum over arbitrary Gaussian channels. The separate outputs
need not admit a joint realization. Fix one input. Varying just this
factor at a minimum tests \emph{all} outputs with their assigned
weights and gives a direct-sum bound for a logarithmic mean. Fix an
output instead. The projections of a centered observable onto different
input factors are orthogonal in a product state. This gives a variance
bound in the opposite summation order. Interpolation combines these
bounds into a strict comparison for thermal dissipation.
A spectral estimate for additive noise keeps the thermal evolution
exact throughout the regularization.

We use the strict support estimate of Lemma~\ref{lem:strict}
to prove Theorem~\ref{t:universal}. Maximizing a minimum over
a simplex of weights forces each individual excess to be nonpositive.
The same mechanism gives the compound capacity formula
in Section~\ref{s:compound}. For the finiteness test in
Section~\ref{s:rank}, we decompose the logarithms of the covariance
eigenvalues into positive and negative levels and track the ranks
on every level.

\section{Gaussian data and a sharp relative entropy comparison}
\label{s:notation}

\subsection{States and channels}

We use $R=(Q_1,P_1,\ldots,Q_d,P_d)^T$ on $L^2(\R^d)$, with
$[R_a,R_b]=\mathrm i J_{ab}$ and $J$ the direct sum of
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Write $a_k=(Q_k+\mathrm iP_k)/\sqrt2$,
$N=\sum_k a_k^\dagger a_k$ and $L=I+N$. We use $\Tr$ for the
operator trace and $\tr$ for the ordinary matrix trace.
The first moment is $\mu=\Tr\rho R$. We use the symmetrized
second moment $M_{ab}=\Tr\rho(R_aR_b+R_bR_a)/2$ and
$V_\rho=M-\mu\mu^T$, with products interpreted as forms.
Displacement by $x$ is implemented by
$W(x)=\exp(-\mathrm i x^T J R)$, so $W(x)^*RW(x)=R+x$.

Recall the finite-mode Gaussian formulas \cite{Serafini,Caruso}.
The characteristic function of a centered Gaussian state of
covariance $V$ is $\Tr\rho\exp(\mathrm i z^T R)=\exp(-z^T Vz/2)$.
A real symmetric $V$ is a physical covariance exactly when
$V+\mathrm i J/2\succeq0$. It is then positive definite. In
Williamson coordinates it has blocks $(n_a+1/2)I_2$, $n_a\ge0$,
and the corresponding Gaussian is a product of thermal states.
Its entropy and the one-mode thermal law are given by
\[
 s(V)=\sum_a g(n_a),\qquad
 g(n)=(n+1)\log(n+1)-n\log n,\qquad
 p_k(n)=\frac{n^k}{(n+1)^{k+1}},
\]
with $0\log0=0$ and the vacuum at $n=0$. Faithfulness means
$n_a>0$ for all $a$. In that case the Gibbs matrix $\beta_V$ is
defined by $-\log\sigma=\tfrac12 R^T\beta_V R+\mathrm{const}$
for the centered Gaussian $\sigma$. Its blocks in the same
coordinates are $h_a I_2$, $h_a=\log(1+1/n_a)$, and it transforms
as a quadratic form. Continuity on faithful covariances follows
also by taking convergent subsequences of Williamson frames locally.
The frames and their inverses are locally bounded, by the covariance
decomposition and the symplectic inverse formula.

There are finitely many input systems $A_i$ of $d_i\ge1$ modes.
The list of output experiments is finite unless specified otherwise.
Write $J_{\rm in}=\bigoplus_i J_i$. For each output $j$ we have a
real matrix $K_j=(K_{j1}\ \cdots\ K_{jk})$ and real symmetric
noise $Y_j$ on $m_j$ real coordinates. Here $k$ is the number of
inputs. For a quantum output $m_j$ is twice the mode count and
$J'_j$ is its commutator matrix. For a classical output $J'_j=0$.
The operation $\Phi_j$ acts on characteristic functions by
\begin{equation}\label{e:characteristic}
    \chi_{\Phi_j\rho}(z)=
        \chi_\rho(K_j^T z)e^{-z^TY_jz/2},\qquad
    Y_j+\tfrac{\mathrm i}2(J'_j-K_jJ_{\rm in}K_j^T)\succeq0.
\end{equation}
Output translations can always be suppressed. A covariance $V$
is sent to $K_j V K_j^T+Y_j$. In particular, for product states
the output covariance is
\begin{equation}\label{e:covariance}
        \sum_i K_{ji}V_{\rho_i} K_{ji}^T+Y_j .
\end{equation}
For classical outputs we work on coordinates satisfying
$\ker Y_j\cap\ker K_j^T=\{0\}$, omitting deterministic directions.
Every input state gives an absolutely continuous law. Indeed
a faithful thermal input gives a nondegenerate Gaussian law.
A Lebesgue null set has a positive measurement effect of zero
expectation in this faithful state, hence zero effect.

A quantum output admits a dilation by finitely many vacuum modes
followed by a symplectic transformation and a partial trace. To see
this directly, factor the positive matrix in \eqref{e:characteristic}
as $ZZ^\dagger$ and interlace the real and imaginary columns with
the appropriate sign to obtain a real $B$ with
\[
          BB^T/2=Y_j,\qquad BJ_E B^T=J'_j-K_jJ_{\rm in}K_j^T .
\]
For each column $x+\mathrm i y$ of $Z$, take the pair
$\sqrt2(x,-y)$. The rows of $(K_j\ B)$ are canonical and extend
to a symplectic basis. The vacuum characteristic function gives
\eqref{e:characteristic}.

\subsection{Entropy and energy}

Write $S_j$ for the entropy appropriate to output $j$. On a real
Gaussian law of covariance $W$ it is
$\tfrac12\log\det(2\pi e W)$ and we put $\beta_W=W^{-1}$.
Write $D$ for relative entropy, given by
$\Tr\rho(\log\rho-\log\sigma)$ for states and
$\int p\log(p/q)$ for densities whenever these expressions are
defined, with the usual lower semicontinuous extensions. We use data
processing, joint lower semicontinuity and the Gibbs variational
inequality \cite{Holevo}. For a finite-energy
state and a faithful centered Gaussian reference $\sigma$ of
covariance $V$,
\begin{equation}\label{e:gibbs}
   D(\rho\Vert\sigma)=S(\sigma)-S(\rho)
                    +\tfrac12\tr\beta_V(M_\rho-V).
\end{equation}
The same identity holds for a classical law with second moment $M_\rho$
and finite divergence to a nondegenerate Gaussian. At any finite-energy
input, each output has finite entropy. For quantum outputs use
\[
          S(\gamma)\le d\,g(\Tr N\gamma/d)
\]
on $d$ modes, by comparison to a product thermal state. For a classical
output compare the input to a faithful thermal product, apply data
processing, and use \eqref{e:gibbs} on the output. Both the absolute
output entropies and their divergences from fixed faithful Gaussian
references are bounded by a constant times one plus the input energy.

We recall two consequences. First, a finite divergence from a faithful
Gaussian reference forces finite energy. In the variational inequality
use bounded truncations of $-\tfrac12\log\sigma$ and
$\Tr\sqrt{\sigma}<\infty$. Second, the states of bounded energy are
trace-norm compact and entropy is continuous on this set, also with
a fixed finite-dimensional ancillary system. Indeed the number cutoff
at $m$ misses mass $p\le E/(m+1)$ at energy $E$, which gives uniform
trace-norm approximation by finite blocks. Pinching into the two
blocks changes entropy by at most the binary entropy of $p$, by
recording the block in a two-level system. The upper block contributes
at most $p[d\,g(E/(pd))+\log d_0]$ with ancilla dimension $d_0$.
This tends to zero uniformly. Compactness follows by approximation
and lower semicontinuity of energy.

\subsection{The matrix criterion}

Take faithful centered Gaussian input references $\sigma_i$ and
output references $\tau_j=\Phi_j(\bigotimes_i\sigma_i)$, assumed
faithful at quantum outputs. Write $\beta_i,\beta'_j$ for their
Gibbs matrices, and let $c_j,\lambda_i>0$.

\begin{theorem}\label{t:contraction}
For all centered finite-energy input states $\rho_i$ one has
\begin{equation}\label{e:network}
  \sum_j c_j D\!\left(\Phi_j\!\left(\bigotimes_i\rho_i\right)
                           \Big\Vert\tau_j\right)
         \le \sum_i\lambda_i D(\rho_i\Vert\sigma_i)
\end{equation}
if and only if
\begin{equation}\label{e:block}
       B_i:=\lambda_i\beta_i-\sum_j c_j K_{ji}^T\beta'_j K_{ji}
                                      \succeq0\quad\text{for all }i .
\end{equation}
For inputs with unrestricted means the necessary and sufficient
condition is
\begin{equation}\label{e:full}
       \bigoplus_i\lambda_i\beta_i-
                       \sum_j c_j K_j^T\beta'_j K_j\succeq0 .
\end{equation}
\end{theorem}

This criterion also holds for an arbitrary family of outputs if
the matrix bounds are imposed on every finite subfamily. All
divergences are nonnegative, so the sum in \eqref{e:network} is
the supremum of its finite subsums. The same convention applies
to the comparisons with memory in Section~\ref{s:memory}.
Zero output weights may be omitted. If $\lambda_i=0$, the block
bound forces $K_{ji}=0$ at every positive-weight output. Conversely
a nonzero such gain violates the comparison by the displacement
test below. A slot with all these gains zero can simply be omitted.
We use strictly positive weights in the proofs.

For a balanced beam splitter retaining the sum mode of two independent
inputs, take the same thermal reference $\tau$ of positive temperature
in both slots. For centered inputs \eqref{e:network} gives
\[
   D(\rho_{\rm out}\Vert\tau)
          \le\tfrac12 D(\rho_1\Vert\tau)+\tfrac12 D(\rho_2\Vert\tau).
\]
Displacing the two references in the same direction violates this
inequality. If a joint input were allowed, one could mix these two
equal displacements with their simultaneous negatives. The resulting
centered joint input violates the analogous half-weight bound on the
joint divergence for sufficiently large displacements.

\begin{proof}[Necessity and the reduction to strict quantum data]
For \eqref{e:block} vary only input $i$, using the equal mixture
of the reference displaced by $\pm tv$. The input and output
entropy increments lie between zero and $\log 2$, by the entropy
bound for a binary mixture. Divide \eqref{e:network} by $t^2/2$ and
let $t\to\infty$. Equation~\eqref{e:gibbs} gives $v^TB_i v\ge0$.
For arbitrary means use displacements of the references to get
\eqref{e:full}. Conversely \eqref{e:full} implies \eqref{e:block}
and accounts exactly for the increments from arbitrary means in
\eqref{e:gibbs}. It suffices to treat centered inputs.

Increase all $\lambda_i$ slightly to make \eqref{e:block} strict.
A classical output $Y$ can be encoded by displacing the positions
of vacuum modes by $tY$, giving a Gaussian quantum channel with
faithful reference output. Indeed its reference covariance has
position block $t^2 W+I/2$ and momentum block $I/2$, with $W>0$
the reference law covariance. Measuring the positions and dividing
by $t$ returns $Y+G_t$ with independent Gaussian noise of covariance
$I/(2t^2)$. Data processing bounds the encoded divergence between
the original divergence and that for the smoothed laws. These
converge to the same value by lower semicontinuity. Applied to
displacements of the reference, this also gives convergence of
the corresponding pulled-back Gibbs matrices by polarization.
Thus for large $t$ the strict block inequalities persist.

Finally add sufficiently small isotropic Gaussian displacement noise
to all quantum outputs, updating the references. Both
\eqref{e:block} and the positivity in \eqref{e:characteristic}
are now strict. The noisy outputs converge in trace norm as the
added noise tends to zero. Apply lower semicontinuity, then undo
the encoding in the limit just proved and decrease the weights to
their original values.
\end{proof}

\section{A variational minimum and its second variation}
\label{s:min}

For the rest of the proof of Theorem~\ref{t:contraction} we use
strict quantum data as above and choose Williamson coordinates
independently at all input and output references. Strict positivity
in \eqref{e:characteristic} allows us to factor off positive isotropic
displacement noise also in these coordinates.

\subsection{A bound for the output logarithm}

A lower bound on the spectrum near zero is needed when we vary
one input and keep all the outputs. It suffices to control a small
power of the noisy state. Write $\gamma_v$ for the Gaussian law
of covariance $vI$ and set
\[
       A_v=\int W(x)\omega W(x)^*\,\gamma_v(\dd x)
\]
for an arbitrary state $\omega$ on finitely many modes.

\begin{lemma}\label{lem:log}
For $v>0$ the state $A_v$ is faithful and
$0\le-\log A_v\le C(I+N)$ as forms, for a constant depending
on $v$ and $\omega$.
\end{lemma}

\begin{proof}
Choose $b>\max(v,1)$. Noise of covariance $I$ is coherent-state
measurement followed by preparation of the measured coherent state.
Indeed the vacuum measurement seed and the prepared vacuum each
supply a factor $e^{-|z|^2/4}$ in the characteristic function.
Consequently $A_b$ is a mixture of coherent states whose mixing
density is a probability law convolved with $\gamma_{b-1}$.
Keeping the mass of a fixed ball gives a lower bound
$c e^{-C|x|^2}$ for this density. A centered isotropic Gaussian mixture of
coherent states is thermal, as follows again by characteristic
functions. Hence $B=A_b\ge c_1 e^{-c_2N}$.

Let $A=A_v$. For $r>1$ sufficiently close to one,
$\dd\gamma_b/\dd\gamma_v\in L^r(\gamma_v)$. The integrand of each
unit-vector expectation lies between zero and one. H\"older's
inequality gives, with $\theta=1-1/r$,
\[
          \langle u,Bu\rangle\le C\langle u,Au\rangle^\theta .
\]
In particular $A$ is injective. For $P_t=\mathbf 1_{[0,t]}(A)$,
\[
       \|B^{1/2}P_t B^{1/2}\|=\|P_t B P_t\|\le Ct^\theta .
\]
Take $0<q<\theta$. Integrating against $qt^{-q-1}\dd t$ on $(0,1)$
and adding $B$ proves that $A^{-q/2}B^{1/2}$ is bounded, by spectral
calculus. Thus $B^{1/2}=A^{q/2}T$ with bounded $T$, and
$c_1e^{-c_2N}\le B\le\|T\|^2 A^q$.
Apply operator monotonicity of the logarithm, adding a positive
scalar to both sides before taking the decreasing limit.
\end{proof}

\subsection{A regularized minimum}

Write $\omega_j=\Phi_j(\bigotimes_i\rho_i)$, $V_i^0=V_{\sigma_i}$
and $M_i=M_{\rho_i}$. For $\zeta>0$ minimize
\begin{align}
   \mathcal J_\zeta(\rho)
    ={}&\sum_j c_j\big(S(\omega_j)-S(\tau_j)\big)
        -\sum_i\lambda_i\big(S(\rho_i)-S(\sigma_i)\big)
        \notag\\
      &+\frac12\sum_i\tr B_i(M_i-V_i^0)
             +\zeta\sum_i\Tr\rho_i L_i^4
           \label{e:functional}
\end{align}
over product inputs of finite fourth number moments, with arbitrary
means. At centered inputs the first three sums are precisely the
right side of \eqref{e:network} minus the left, by
\eqref{e:gibbs} and \eqref{e:covariance}. The uncentered second
moment in \eqref{e:functional} gives a positive cost for each mean.

Suppose a centered input violates the desired bound. Normalized number
cutoffs converge in trace norm and in the second moments, by Hilbert--Schmidt convergence of
$L^{1/2}P_m\sqrt{\rho}$ to $L^{1/2}\sqrt{\rho}$ for the cutoffs $P_m$.
Input and output entropies converge by the energy bound.
Thus a fixed finite cutoff yields a value below $-a$ for some $a>0$
and all sufficiently small $\zeta$. The cutoff need not be centered.
Since $B_i>0$ and $g(x)=O(1+\log(1+x))$, the corresponding sublevel
sets have uniformly bounded energy independently of $\zeta$.
For each fixed $\zeta$ they have bounded fourth moments. Compactness,
entropy continuity and lower semicontinuity of the positive terms
give a minimum. Until the last step all states $\rho_i,\omega_j$
refer to such a minimizer.

\subsection{Gibbs equations}

Let $T_{ji}$ be the channel from input $i$ to output $j$ obtained
by inserting the other minimizing states. Write
$H'_j=-\log\omega_j$. Lemma~\ref{lem:log} gives $H'_j\le CL'_j$,
where a prime denotes an output quantity. In particular
$T_{ji}^*H'_j\le C_iL_i$ as forms, by the second-moment formula.
The pullback of a positive observable is defined by increasing
bounded spectral truncations.

When varying factor $i$ alone, replace each output entropy
$S(T_{ji}\nu)$ by its upper bound $\Tr (T_{ji}\nu)H'_j$.
This leaves equality at $\rho_i$. Consequently $\rho_i$ minimizes
the resulting upper bound. Up to a constant it is
$\Tr\nu A_i-\lambda_i S(\nu)$ with
\begin{equation}\label{e:ham}
     A_i=\sum_j c_j T_{ji}^*H'_j+
                 \tfrac12 R_i^T B_i R_i+\zeta L_i^4 .
\end{equation}
The following details of the Gibbs argument follow
\cite[Lemma~7]{GA}. On one input suppress the index and write
$A=\zeta L^4+L^{1/2}TL^{1/2}$ with $T$ bounded positive.
The form domain is $\mathcal D(L^2)$ and the form is closed
by equivalence of the form norms. It has compact resolvent, and
the min--max principle gives $\Tr e^{-bA}<\infty$ for every $b>0$.
For a normalized eigenvector $v$ at eigenvalue $u$, testing the form
equation on number vectors gives
\[
    \zeta L^{7/2}v=u L^{-1/2}v-TL^{1/2}v .
\]
The right side has norm at most $u+\|T\|(u/\zeta)^{1/8}$,
so $v$ belongs to $\mathcal D(L^{7/2})$ and the Gibbs state has
finite seventh number moment. It is admissible and is the unique
minimizer by the relative entropy identity. We obtain faithful
states satisfying
\begin{equation}\label{e:stationary}
       \lambda_i H_i^{\rm in}=A_i+\mathrm{const},\qquad
       H_i^{\rm in}=-\log\rho_i\le C_i L_i^4 .
\end{equation}
The constants in the moment and logarithm bounds may depend on
$\zeta$.

The output states have finite seventh number moments as well.
Indeed in a vacuum dilation each output ladder is a fixed linear
combination of input and vacuum ladders. A word of length $b$ in
the latter, multiplied on the right by $(I+N_{\rm tot})^{-b/2}$,
is bounded by the number-basis shift formula. The square of the
norm of each such word for $b\le7$ is therefore controlled by
the seventh moment. Expanding powers of output number operators
in normally ordered products proves the assertion. These arguments
extend from finite number support by approximation.

\subsection{A single variation and several outputs}

For a faithful state $\gamma$ with eigenvalues $p_l$ use its
eigenbasis and put
\[
 \ell(x,y)=\frac{x-y}{\log x-\log y},\qquad
 \ell(x,x)=x,\qquad
 \|Z\|_{\ell,\gamma}^2=\sum_{l,k}\ell(p_l,p_k)|Z_{lk}|^2 .
\]
We use $\ell^{-1}$ on a norm to denote reciprocal entry weights.
The arithmetic norm has weights $(p_l+p_k)/2$ and dominates the
logarithmic norm. A centered test satisfies $\Tr\gamma Z=0$.

\begin{lemma}\label{lem:hessian}
For each $i$ and bounded tests $Z_j$ centered at $\omega_j$,
\begin{equation}\label{e:hessian}
     \left\|\sum_j\sqrt{c_j}\,T_{ji}^*Z_j\right\|_{\ell,\rho_i}^2
                  \le\lambda_i\sum_j\|Z_j\|_{\ell,\omega_j}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Changing only input $i$ to a state $\nu$ with finite fourth number
moment changes \eqref{e:functional} by exactly
\[
         \lambda_i D(\nu\Vert\rho_i)
                   -\sum_j c_j D(T_{ji}\nu\Vert\omega_j)\ge0 .
\]
This follows by expanding and using \eqref{e:stationary}.
Take $\nu=\rho_i+tX$ with $X$ traceless Hermitian on a finite
eigenblock. Both signs of small $t$ are admissible by the Gibbs
regularity above. The coefficient of $t^2$ in the input divergence
is $\tfrac12\|X\|_{\ell^{-1},\rho_i}^2$, by the divided difference
of $\log$. For the output terms take Hermitian tests supported
on finite eigenblocks and centered by subtracting scalar identities.
Use each $t Z_j/\sqrt{c_j}$ in the Gibbs variational lower bound
for the divergence. The log partition function has quadratic
coefficient $\|Z_j\|_{\ell,\omega_j}^2/(2c_j)$ by differentiation
of the matrix exponential on the finite block. Outside it the
test is scalar. Writing $U=\sum_j\sqrt{c_j}\,T_{ji}^*Z_j$, we obtain
\[
  2\Tr XU-\lambda_i\|X\|_{\ell^{-1},\rho_i}^2
                     \le\sum_j\|Z_j\|_{\ell,\omega_j}^2 .
\]
The optimal unrestricted $X$ has entries
$\ell(p_l,p_k)U_{lk}/\lambda_i$ and is traceless since $U$ is
centered. Finite cutoffs approximate it in reciprocal norm, and
correcting one diagonal entry preserves the trace constraint
because the diagonal sum is continuous in this norm. This proves
\eqref{e:hessian} for these tests. Complexification follows by
separating Hermitian and skew-Hermitian parts. Finally the centered
finite cutoffs converge in arithmetic norm, as do the pullbacks by
the Schwarz inequality for unital completely positive maps.
\end{proof}

\section{The two summation orders}\label{s:four}

\subsection{Thermal coordinates}

On every system use the column
$r=(a_1,\ldots,a_d,a_1^\dagger,\ldots,a_d^\dagger)^T$.
Write $r=UR$ for this unitary change of coordinates. Put
$\mathsf S=\diag(I,-I)$ and use
\[
  h=\diag(h_1,\ldots,h_d,h_1,\ldots,h_d),\qquad
  D^+=\diag(n,n+1),\qquad D^-=\diag(n+1,n)
\]
with $n$ the vector of occupations of the reference. Thus
$D^\pm=U(V\mp\mathrm iJ/2)U^\dagger$ for the reference covariance
$V$. At output $j$ write $E_j^\pm$ and $h'_j$ in place of $D^\pm$
and $h$. The complex gains $C_{ji}=U'_j K_{ji}U_i^\dagger$
satisfy $r'_j=\sum_i C_{ji}r_i+C_{jE}r_E$ in a vacuum dilation.
The strict hypotheses give one number $0<\kappa<1$ such that
\begin{align}
  \sum_j c_j C_{ji}^\dagger h'_j C_{ji}
                       &\preceq\kappa\lambda_i h_i ,
               \label{e:inputstrict}\\
  \sum_i C_{ji}D_i^\pm C_{ji}^\dagger
                       &\preceq\kappa E_j^\pm .
               \label{e:outputstrict}
\end{align}
The first assertion is \eqref{e:block} in these coordinates. For
the second, subtract the sum on the left from $E_j^\pm$ and use
\eqref{e:covariance}. The difference is the conjugate by $U'_j$
of the positive matrix in \eqref{e:characteristic} or of its
complex conjugate.

For vectors $Z_j$ of centered output tests, one per ladder
component, define
\begin{equation}\label{e:linear}
      (\mathcal L Z)_i=\sum_j\sqrt{c_j/\lambda_i}\,
                            C_{ji}^\dagger T_{ji}^* Z_j .
\end{equation}
We compare entry weights on the two sides of this map. At either
end let $a$ index a ladder component, $h_a$ its doubled thermal
parameter, $d_a^\pm$ its diagonal entries in $D^\pm$ or $E^\pm$,
and $p_l$ the eigenvalues of the \emph{current} state $\rho_i$ or
$\omega_j$. A weight $w_{a,lk}$ assigns squared norm
$\sum_{a,l,k}w_{a,lk}|(Z_a)_{lk}|^2$, summed also over the
systems on the given side. Say that a weight satisfies comparison
when
\[
                 \|\mathcal L Z\|_w^2\le\kappa\|Z\|_w^2 .
\]

\begin{lemma}\label{lem:four}
Comparison holds for the four weights
\begin{equation}\label{e:four}
 \frac{p_l}{h_a},\qquad \frac{p_k}{h_a},\qquad
 d_a^+\ell(p_l,p_k),\qquad d_a^-\ell(p_l,p_k).
\end{equation}
So does the weight
\begin{equation}\label{e:M}
                  M_{a,lk}=\ell(d_a^+p_l,d_a^-p_k).
\end{equation}
\end{lemma}

\begin{proof}
Write $\|Z\|_{\gamma,R}^2=\Tr\gamma Z^\dagger Z$ and
$\|Z\|_{\gamma,L}^2=\Tr\gamma ZZ^\dagger$. These have weights
$p_k,p_l$ respectively. The elementary estimate at fixed $j$ is
\begin{equation}\label{e:bessel}
 \sum_i\|T_{ji}^*Z\|_{\rho_i,\nu}^2
           \le\|Z\|_{\omega_j,\nu}^2,\qquad \nu=L,R ,
                    \qquad\Tr\omega_j Z=0 .
\end{equation}
Indeed in the right state norm for the product $\bigotimes_i\rho_i$,
the subspaces of centered tests acting on distinct factors are
orthogonal. The inner product of $\Phi_j^*Z$ with a test on $i$
is that of $T_{ji}^*Z$ with that test. Thus \eqref{e:bessel}
follows by Bessel's inequality and Schwarz for $\Phi_j^*$. Taking
adjoints gives the other norm.

For either of the first two weights first sum the output components
at fixed $i$. By \eqref{e:inputstrict} the row with blocks
\[
   \sqrt{c_j/\lambda_i}\,h_i^{-1/2}C_{ji}^\dagger(h'_j)^{1/2}
\]
has squared operator norm at most $\kappa$. Tensor with the
corresponding state norm at input $i$ and sum over $i$. This gives
\[
  \sum_{i,a}\frac{\|(\mathcal L Z)_{ia}\|_{\rho_i,\nu}^2}{h_{ia}}
    \le\kappa\sum_{j,b}\frac1{h'_{jb}}
                   \sum_i\|T_{ji}^*Z_{jb}\|_{\rho_i,\nu}^2 .
\]
Equation~\eqref{e:bessel} proves comparison.

For the other two weights apply \eqref{e:hessian} for each $i,a$
to the tests $(C_{ji}^\dagger Z_j)_a$. Multiply by
$d_{ia}^\pm/\lambda_i$ and sum. Now the sum over $i$ is inside
the matrix weight at fixed $j$. If $z_{j,lk}$ collects the
components $(Z_{jb})_{lk}$ and $p'_{jl}$ are the output eigenvalues,
the bound is
\[
  \sum_{j,l,k}\ell(p'_{jl},p'_{jk}) z_{j,lk}^\dagger
       \left(\sum_i C_{ji}D_i^\pm C_{ji}^\dagger\right) z_{j,lk}.
\]
Equation~\eqref{e:outputstrict} proves comparison in this order.

To pass to \eqref{e:M}, use the four-weight interpolation theorem
of \cite[Theorem~3.1]{OpenAI} for $\kappa^{-1/2}\mathcal L$.
Absorb the positive measure $\ell(p_l,p_k)$ into the coordinates
at each end. Set
\[
  m=h_a^{-1},\quad x=\tfrac12\log(p_l/p_k),\quad
  y=\tfrac12\log(d_a^+/d_a^-),\quad
  f(u)=u/\sinh u,\quad f(0)=1.
\]
Since $\ell(d_a^+,d_a^-)=m$, the four weights relative to this
measure are $m f(x)e^{\pm x}$ and $m f(y)e^{\pm y}$. The theorem
gives comparison for $m f(x)f(y)/f(x+y)$, which restores exactly
\eqref{e:M} upon multiplication by the measure.

For clarity, take as source tests finite eigenblocks centered by
subtracting scalar identities, separately in each component.
They have only finitely many parameter values $(m,x,y)$, since
the entire diagonal has $x=0$. Multiplication by any function
of the parameters preserves this test space, including the
centering constraint. These are the source hypotheses in the
cited theorem. Output and input eigenvalue lists are countable.
For general bounded tests use centered cutoffs in arithmetic
norm. Their images converge in arithmetic norm by Schwarz, and
this norm controls the $M$ norm up to a finite thermal factor.
\end{proof}

\section{Dissipation and the vanishing penalty}\label{s:dissipation}

\subsection{The defect of thermal balance}

For a state $\gamma$ at one of the systems write $\langle X\rangle
=\Tr\gamma X$ and $\widetilde r_a=r_a-\langle r_a\rangle$.
Set $s_a=\mathsf S_{aa}$. For a bounded test $Z$ define
\begin{equation}\label{e:defect}
 q_a(Z)=\langle\widetilde r_a^\dagger Z\rangle
                   +s_a d_a^+\langle[r_a^\dagger,Z]\rangle .
\end{equation}
Products with a ladder operator use the finite-energy pairing.
For the annihilation component of one mode this reads
\[
 q^+(Z)=(n+1)\langle\widetilde a^\dagger Z\rangle
                           -n\langle Z\widetilde a^\dagger\rangle .
\]
The creation component gives $q^-(Z)=\overline{q^+(Z^\dagger)}$.
The tests need not be centered, since $q_a(I)=0$.
The value of $q^+$ on the matrix unit $|l\rangle\langle k|$
in the current eigenbasis is
\[
            \big((n+1)p_k-np_l\big)\overline{\widetilde a_{lk}} .
\]
Define $Q(\gamma)$ as the sum over modes of the squared dual $M$ norms
of $q^+$. Both components together give $2Q(\gamma)$.

These dual norms are finite at the minimizer. Indeed with
$H=-\log\gamma\le C L^4$, the contribution of each entry is
\begin{align}
 \frac{\big((n+1)p_k-np_l\big)^2}{\ell(np_l,(n+1)p_k)}
             |\widetilde a_{lk}|^2
  &\le C_n(p_l+p_k)(1-\log p_l-\log p_k)
                              |\widetilde a_{lk}|^2 .
                 \label{e:defectbound}
\end{align}
For a cross term involving $p_k(-\log p_l)$ sum first over $l$,
using
$\langle\widetilde a v_k,H\widetilde a v_k\rangle
 \le C\|L^2\widetilde a v_k\|^2\le C'\|L^{5/2}v_k\|^2$
on eigenvectors $v_k$. A term with $p_k(-\log p_k)$ uses the
product of the fourth and first moments of $L$ on $v_k$, bounded
by its fifth moment by H\"older. Interchange the indices and take
adjoints for the other terms. All sums are finite.
The functionals in \eqref{e:defect} are also continuous in the
arithmetic norm by Cauchy--Schwarz and finite energy. Approximation
in that norm identifies the dual $M$ pairing with the stated
expectations on bounded tests. In each component the $M$ weight
of a diagonal entry is $p_l/h_a$. Hence subtracting the mean is
orthogonal projection off the constants in this norm. The dual
norm is unchanged on restriction to the centered tests.

\subsection{Transport through a Gaussian dilation}

The output and input functionals, with a prime for outputs, satisfy
\begin{equation}\label{e:transfer}
      q'_{jb}(Z)=\sum_{i,a}\overline{C_{ji,ba}}\,
                                 q_{ia}(T_{ji}^*Z).
\end{equation}
We include the calculation because the complex conjugation and
the two thermal weights are important for active Gaussian operations.

Fix $j$ and include the vacuum environment as one more factor in
the sums temporarily. Write $C_i=C_{ji}$ and let $w_i$ collect
$\langle[r_{ia}^\dagger,T_{ji}^* Z]\rangle$.
Write $w'$ for the analogous output column. On the test
$Z=\exp(\mathrm i\eta^T r')$, where $\eta^T r'$ is a real linear
combination of quadratures, the commutation relations give
\[
       w'=-\mathrm i\mathsf S'\eta\langle Z\rangle,\qquad
       w_i=-\mathrm i\mathsf S_i C_i^T\eta\langle Z\rangle
                  =\mathsf S_i C_i^T\mathsf S' w' .
\]
The expectation terms involving $\widetilde r^\dagger$ in
\eqref{e:defect} transform by $\overline C_i$ directly by the
dilation and the product state, with the means transforming by
the same rule. For the commutators the required identity is
\[
   \sum_i\overline C_i D_i^+\mathsf S_i w_i
    =\left(\sum_i\overline C_i D_i^+ C_i^T\right)\mathsf S'w'
    =E_j^+\mathsf S'w'.
\]
The last equality is the unsymmetrized covariance identity for
the \emph{reference} product including the vacuum. The vacuum
defect vanishes at $n=0$. Thus \eqref{e:transfer} holds for Weyl
tests. Both sides are normal linear functionals on bounded operators,
by finite energy. The linear span of the Weyl operators is ultraweakly
dense, giving the full identity.

It follows that the transpose of \eqref{e:linear} sends
$(\sqrt{\lambda_i}q_i)_i$ to $(\sqrt{c_j}q'_j)_j$.
Duality in Lemma~\ref{lem:four} gives
\begin{equation}\label{e:Q}
                    \sum_j c_j Q(\omega_j)
                         \le\kappa\sum_i\lambda_i Q(\rho_i).
\end{equation}

\subsection{Pairing with the thermal generator}

At a reference of covariance $V^0$ use the thermal
Ornstein--Uhlenbeck generator
\begin{align*}
   \mathcal G\gamma
      &=\sum_b\big((n_b+1)\mathcal D[a_b]\gamma
                            +n_b\mathcal D[a_b^\dagger]\gamma\big),\\
   \mathcal D[A]\gamma
      &=A\gamma A^\dagger
             -\tfrac12(A^\dagger A\gamma+\gamma A^\dagger A).
\end{align*}
The ladders here are uncentered. On characteristic functions
the corresponding evolution is
\begin{equation}\label{e:ou}
     \chi_t(z)=\chi_0(e^{-t/2}z)
                   \exp\big(-(1-e^{-t})z^TV^0z/2\big).
\end{equation}
For example, couple each mode to its reference mode by a beam
splitter with angle $\theta$, $\cos\theta=e^{-t/2}$. This gives
\eqref{e:ou}. Expanding the unitary with generator
$a^\dagger b-ab^\dagger$ through order $\theta^2$ and tracing
the reference mode $b$ gives zero at first order and
$(n+1)\mathcal D[a]+n\mathcal D[a^\dagger]$ at second order,
using $\langle b^\dagger b\rangle=n$ and $\langle b^2\rangle=0$.
Since $\theta^2/t\to1$, this gives the stated generator. The
expansion is valid in trace norm for finite fourth number moments
by the spectral theorem applied to a purification. Each word of
degree at most four acts on that vector by the number-shift bound.

All inputs can evolve for the same time. Substituting \eqref{e:ou}
in \eqref{e:characteristic} and using \eqref{e:covariance} at the
references yields \eqref{e:ou} at every output. Differentiating
the product at zero gives
\begin{equation}\label{e:simultaneous}
       \sum_i T_{ji}(\mathcal G_i\rho_i)
                                   =\mathcal G'_j\omega_j.
\end{equation}
The uncentered second moment evolves as
$M_t=e^{-t}M_0+(1-e^{-t})V^0$.

For use in the Gibbs equations we specify the weighted pairings.
At our states $L^2(\mathcal G\gamma)L^2$ is trace class.
For example $L^2 a\sqrt\gamma$ and $L^2a^\dagger a\sqrt\gamma$
are Hilbert--Schmidt by the moment bounds, and the remaining factors
are treated the same way. Thus any observable bounded in absolute
form by $CL^4$ pairs with $\mathcal G\gamma$ by inserting $L^{-2}$
on each side of the observable. For a positive pullback
$T_{ji}^*H'_j$ this pairing equals that with $H'_j$ after applying
$T_{ji}$. Indeed split the sandwiched generator into its positive
and negative parts and conjugate each by $L^{-2}$. The resulting
positive trace-class operators have finite fourth moments. For
each one the assertion follows by bounded truncations and monotone
convergence. The moment identities from \eqref{e:ou} hold in the
same pairing, either by the generator on quadratic polynomials
or by first cutting off the state in number and then passing to the
limit by the shift estimates.

For a current state $\gamma$ with reference Gibbs matrix $\beta$,
\begin{equation}\label{e:entropy-pair}
     \Tr(\mathcal G\gamma)(-\log\gamma)
           = Q(\gamma)-\tfrac12\tr\beta(V_\gamma-V^0).
\end{equation}
To verify this formula consider one mode and write
$k_{lk}=(n+1)p_k-np_l$, $h=\log(1+1/n)$. Expansion in the
eigenbasis gives the entropy pairing as
\[
           \sum_{l,k}k_{lk}\log(p_k/p_l)|a_{lk}|^2 .
\]
Indeed the two jump terms give the logarithms at the arrival
indices and the anticommutators give the negatives at the
departure indices. Absolute convergence follows from the estimates
after \eqref{e:defectbound} with uncentered ladders. To compute
the pairing with the unbounded logarithm one can first use its
bounded spectral truncations. They converge as forms on
$\mathcal D(L^2)$ and are uniformly dominated by $CL^4$, which
allows passage against the sandwiched trace-class operator.
Replacing $a$ by its centered version does not change this sum,
since the diagonal coefficient vanishes. The contribution to $Q$
is
\[
        \sum_{l,k} k_{lk}\big(h+\log(p_k/p_l)\big)
                                        |\widetilde a_{lk}|^2
\]
by the logarithmic mean formula. The extra term is
$h(\langle\widetilde a^\dagger\widetilde a\rangle-n)$, precisely
the contribution to $\tfrac12\tr\beta(V_\gamma-V^0)$. Summing
gives \eqref{e:entropy-pair}.

\subsection{The limit of the regularized minimizers}

\begin{proof}[Completion of the proof of Theorem~\ref{t:contraction}]
Pair \eqref{e:stationary} with $\mathcal G_i\rho_i$ and sum over $i$.
Equations \eqref{e:simultaneous} and \eqref{e:entropy-pair} turn the
logarithms into dissipation and centered energy terms. The derivative
of the quadratic potential uses $M_i$ in place of $V_{\rho_i}$.
By \eqref{e:covariance} and \eqref{e:block}, all centered energy terms
cancel, leaving
\begin{align}
  0={}&\sum_j c_j Q(\omega_j)-\sum_i\lambda_i Q(\rho_i)
       -\tfrac12\sum_i\mu_i^T B_i\mu_i
       +\zeta\sum_i\Tr(\mathcal G_i\rho_i)L_i^4 . \label{e:cancel}
\end{align}
On number vectors of total number $N$ and individual counts $k_b$,
the adjoint on $f(N)$ has value
\[
 \sum_b\big((n_b+1)k_b[f(N-1)-f(N)]
          +n_b(k_b+1)[f(N+1)-f(N)]\big).
\]
For $f(N)=(1+N)^4$ this is $-4N^4+O((1+N)^3)$ uniformly in the
counts. It has a fixed upper bound. With \eqref{e:Q} this proves
\[
 (1-\kappa)\sum_i\lambda_i Q(\rho_i)
           +\tfrac12\sum_i\mu_i^TB_i\mu_i\le C\zeta .
\]
The constant is independent of the minimizer. Thus every input
defect and every input mean tends to zero as $\zeta\downarrow0$.

Extract a trace-norm convergent subsequence of the inputs by the
uniform energy bound. For a finite number-basis matrix unit $Z$,
its $M$ norm in the current eigenbasis is uniformly bounded, since
$M$ is bounded by a fixed multiple of the arithmetic weights.
Both products of $Z$ with a ladder operator are bounded. Passing
to the limit in $q^+(Z)$ therefore gives
\[
              (n+1)a\rho=n\rho a
\]
for each mode of the limiting input, by taking adjoints.
To identify the solution, take number matrix elements. For count
vectors $u,v$ and a mode $b$ the recurrence is
\[
 \sqrt{u_b+1}\,\rho_{u+e_b,v}
       =\frac{n_b}{n_b+1}\sqrt{v_b}\,\rho_{u,v-e_b}.
\]
An entry with different counts on the two sides is zero by reduction
in a differing mode and Hermiticity. Successive diagonal entries differ by a
factor $n_b/(n_b+1)$ per added photon in mode $b$. Normalization
therefore gives exactly $\sigma_i$.

The output states converge to the references as well. The entropies
converge on the bounded energy sets, the positive quadratic potential
is lower semicontinuous, and the quartic penalty is nonnegative.
The lower limit in \eqref{e:functional} is thus at least zero.
This contradicts the negative bound $-a$ and proves the theorem.
\end{proof}

\section{One replacement for all Gaussian operations}
\label{s:replace}

Minimizing a different weighted sum for each choice of weights would
allow the Gaussian inputs to depend on the experiment. We now show how
to make a single choice. A strict quadratic cost makes the minimizing
Gaussian \emph{unique}, even for an objective with many incompatible
outputs. This uniqueness permits simultaneous comparison.

\subsection{Strict support at prescribed entropies}\label{s:support}

For centered Gaussian inputs of covariances $V=(V_i)_i$, write
$e_j(V)$ for the entropy at output $j$, and $s(V_i)$ for the input
entropy. Let
\begin{equation}\label{e:weighted}
       f(V)=\sum_j c_j e_j(V)+\frac12\sum_i\tr H_i V_i .
\end{equation}
Here $c_j\ge0$. An empty output list is allowed.

\begin{lemma}\label{lem:strict}
Suppose that all $H_i>0$, that independent positive definite Gaussian
noise has been added at every output, and that $s_i>0$ for every input.
The minimum of \eqref{e:weighted} subject to $s(V_i)=s_i$ is attained
at a unique tuple $V^*$. All its Gaussian states $\sigma_i$ are faithful.
There are $\lambda_i>0$ and $\alpha>0$ such that for arbitrary centered
finite-energy input states $\rho_i$, with $\omega_j=\Phi_j(\bigotimes_i\rho_i)$,
\begin{align}
  &\sum_j c_j S_j(\omega_j)+\frac12\sum_i\tr H_i V_{\rho_i}-f(V^*)
                                  \notag\\[-2pt]
  &\qquad\ge
       \sum_i\lambda_i\big(S(\rho_i)-s_i\big)
           +\alpha\sum_i D(\rho_i\Vert\sigma_i).
       \label{e:strict}
\end{align}
For noncentered inputs evaluate the relative entropies after centering.
\end{lemma}

\begin{proof}
The quantum entropies are nonnegative and the added noise bounds
the classical Gaussian entropies from below. The trace terms give
compact sublevel sets of physical covariances. Continuity gives
a minimum. Every output is at a smooth point of its Gaussian entropy.
For a faithful Gaussian of covariance $W$ the differential is
$\tfrac12\tr\beta_W\,\dd W$. Indeed the two relative entropies between
nearby centered Gaussians bound the entropy increment from opposite
sides using the initial and final Gibbs matrices. These matrices
vary continuously on the faithful locus. A classical output gives the
same formula with $\beta_W=W^{-1}$. In particular,
\begin{equation}\label{e:grad}
      2\nabla_i f=H_i+\sum_j c_j K_{ji}^T\beta'_j K_{ji}>0 ,
\end{equation}
where $\beta'_j$ is evaluated at the reference output.

If a minimizing input has a pure Williamson mode, it also has a mode
with occupation $n>0$. In this fixed Williamson frame raise the first
occupation to $t$ and lower the second by $u$, with
$g(n)-g(n-u)=g(t)$. Then
$u\sim t\log(1/t)/g'(n)$. The change of $f$ is
$O(t)-b u+o(u)$ with $b>0$ by \eqref{e:grad}, a contradiction.
All the input covariances are therefore interior. The entropy
constraints have nonzero gradients on disjoint blocks. The multiplier
equations read
\begin{equation}\label{e:multipliers}
  \lambda_i\beta_i=H_i+\sum_j c_j K_{ji}^T\beta'_j K_{ji}.
\end{equation}
Each $\lambda_i$ is positive. Choose $\alpha>0$ so small that
$\lambda_i>\alpha$ and $H_i-\alpha\beta_i\succeq0$ for all $i$.
Theorem~\ref{t:contraction}, applied with input weights
$\lambda_i-\alpha$ and omitting zero output weights, gives
\[
   \sum_i\lambda_i D(\rho_i\Vert\sigma_i)
       -\sum_j c_j D(\omega_j\Vert\tau_j)
       \ge\alpha\sum_iD(\rho_i\Vert\sigma_i),
       \qquad \tau_j=\Phi_j\Big(\bigotimes_i\sigma_i\Big).
\]
For centered inputs the left side is the cost difference in
\eqref{e:strict} minus its linear entropy term by
\eqref{e:multipliers}. At equal input entropies, equality of costs
therefore forces equality of the centered states. Displacements
preserve every entropy and centered covariance at issue.
\end{proof}

\subsection{Simultaneous comparison of finitely many tests}

For a tuple $\rho=(\rho_i)_i$ write
$E_j(\rho)=S_j(\Phi_j(\bigotimes_i\rho_i))$. We prove a version that
also applies to ensembles. In an ensemble the output entropy is
computed conditionally on the label and then averaged.

\begin{lemma}\label{lem:family}
Fix finitely many input slots $i$ and Gaussian experiments $j$ on their
product. Let $\rho=(\rho_i)_i$ be a random tuple of finite mean energy.
There is no independence requirement on the random labels. Put
\[
  s_i=\bbE S(\rho_i),\qquad W_i=\bbE V_{\rho_i}.
\]
There exist centered Gaussian covariances $V_i$ such that
\begin{equation}\label{e:family}
     s(V_i)=s_i,\qquad V_i\preceq W_i,\qquad
     e_j(V)\le \bbE E_j(\rho)\quad\text{for every }j .
\end{equation}
If a finite group permutes slots, preserving the tuple law and the
list of experiments, $V$ can be chosen invariant.
\end{lemma}

\begin{proof}
First assume $s_i>0$ and add positive Gaussian noise at each output,
using the same noise in every orbit. Center all conditional states.
Along with the entropy tests include finitely many directional costs
$v^T V_i v$, with targets $v^T W_i v$, and close the list under the group.
Include the trace in each slot. Index the resulting tests by $a$.
Let $d_a(V)$ denote test minus target.
All targets are finite by the mean energy bound and the added noise.
On the compact simplex of all probability vectors $p$ set
\begin{equation}\label{e:envelope}
 m_\delta(p)=\min_{s(V_i)=s_i}
          \left\{\sum_a p_a d_a(V)+\delta\sum_i\tr V_i\right\},
                    \qquad \delta>0 .
\end{equation}
The minimizers lie in a common compact set for fixed $\delta$, by
comparison with fixed thermal inputs. By Lemma~\ref{lem:strict}
there is a unique minimizer $V(p)$. Compactness and uniqueness give
continuity of $V(p)$. Applying \eqref{e:strict} to each realization
and averaging cancels the entropy terms, giving
\begin{equation}\label{e:simplex}
                   m_\delta(p)\le\delta\sum_i\tr W_i .
\end{equation}
The function $m_\delta$ is concave and invariant under the group.
Averaging a maximizer gives an invariant maximizer $p^*$, whose
minimizer $V^*=V(p^*)$ is itself invariant by uniqueness.

For any coordinate $a$, move from $p^*$ toward the vertex $e_a$,
writing $p_t=(1-t)p^*+t e_a$. Evaluating the two minimization problems
at each other's minimizers gives
\[
   (e_a-p^*)\cdot d(V(p_t))
   \le\frac{m_\delta(p_t)-m_\delta(p^*)}{t}
   \le(e_a-p^*)\cdot d(V^*).
\]
The middle expression is nonpositive. Letting $t$ decrease to zero
and using \eqref{e:simplex} yields, for every $a$,
\[
     d_a(V^*)\le p^*\cdot d(V^*)\le\delta\sum_i\tr W_i .
\]
The trace tests allow passage to a convergent subsequence as
$\delta\downarrow0$. The remaining directional inequalities follow
by the finite intersection property on the same compact trace sets.

For the boundary, add noise of variance $\eps$ at every input as
well as at every output. The input entropies are then positive.
The averaged input entropies and quantum output entropies converge by
energy continuity and the integrable thermal bound. Each classical
output law is smoothed by a Gaussian of covariance
$\eps(I+K_jK_j^T)$. Its entropy converges by the Gaussian relative
entropy identity, data processing and lower semicontinuity. The same
argument supplies an integrable bound on the whole interval
$0<\eps\le1$, since the original relative entropy to a fixed
nondegenerate Gaussian reference is bounded by a constant times one
plus the total conditional energy. Compactness under the trace bounds
and continuity on Gaussian covariances now give \eqref{e:family}.
\end{proof}

\subsection{Repeated inputs and a simultaneous choice}
\label{s:universal-proof}

\begin{proof}[Proof of Theorem~\ref{t:universal}]
For a finite-energy state $\rho$ let
\[
       \mathcal K_\rho
        =\{V:V+iJ/2\succeq0,\quad V\preceq V_\rho,\quad
                    s(V)=S(\rho)\}.
\]
This is compact and nonempty by Lemma~\ref{lem:family} with one slot
and the identity experiment. Alternatively one can cool the
Williamson modes of $V_\rho$ until their total entropy is $S(\rho)$.

Consider any finite collection of required inequalities. For each
distinct state in the collection prepare as many slots as its
largest multiplicity in any one inequality. Insert the state in
each such slot. Every experiment acts on the slots it needs and
discards the others. Include all permutations of the slots bearing
the same state. Apply Lemma~\ref{lem:family} with this permutation
group and a deterministic tuple. It gives identical covariances on
all slots bearing the same state and satisfies every required
inequality.

In the product of the compact sets $\mathcal K_\rho$ over all
finite-mode finite-energy states, each inequality specifies a
closed set depending on finitely many coordinates. The preceding
argument gives the finite intersection property. Compactness of the
product gives a single assignment satisfying all the inequalities.
Displace each resulting Gaussian to match the original first moment.
This preserves every output entropy. For a Gaussian input the
assignment fixes the state. Indeed if $U\preceq V$ and $U\ne V$
are physical covariances then the centered Gaussian of covariance
$V$ is a nontrivial mixture of distinct translates of that of
covariance $U$, and strict concavity gives $s(U)<s(V)$.
\end{proof}

\subsection{A measurable assignment preserving products and symmetries}
\label{s:equivariance}

\begin{theorem}\label{t:equivariance}
The assignment in Theorem~\ref{t:universal} can be chosen Borel
for the trace norm, multiplicative on products and equivariant
under Gaussian unitaries. Thus, simultaneously,
\[
 \Gamma(\rho\otimes\tau)=\Gamma(\rho)\otimes\Gamma(\tau),
 \qquad \Gamma(U\rho U^*)=U\Gamma(\rho)U^* .
\]
\end{theorem}

\begin{proof}
Call a set of pairs $(\rho,V)$ compatible if $V\in\mathcal K_\rho$
and every finite list of its pairs satisfies \eqref{e:common}, using
the indicated covariances on the left. Different occurrences of one
state may use different covariances. Means always match and may be
omitted in entropy comparisons. Extend the graph provided by
Theorem~\ref{t:universal} to a maximal compatible set $G$ by Zorn's
lemma. A chain has compatible union because each test is finite.
Write $G_\rho=\{V:(\rho,V)\in G\}$.

Give the finite-energy state space the metric topology of trace-norm
convergence together with convergence of first and second moments.
It has the original Borel sets, since expectations of quadratures
and their symmetrized products are Borel by spectral truncation and
polarization. The closure of $G$ is compatible.
Indeed, approximate each member of a finite list independently
by graph points and use continuity of Gaussian entropies, energy
continuity of quantum entropy and upper semicontinuity of differential
entropy under convergence of laws and second moments. The latter
follows by lower semicontinuity of relative entropy to a fixed
nondegenerate Gaussian. First and second moments of each product
output converge by the Gaussian channel formulas. Thus $G$ is closed by maximality and its fibers are
nonempty compact sets.

If a Gaussian unitary $U$ acts on covariances by $V\mapsto SVS^T$,
then $G_{U\rho U^*}=SG_\rho S^T$. Indeed one may adjoin all the
transformed pairs, absorbing each unitary into the corresponding
experiment, and then apply the inverse. We also have
\begin{equation}\label{e:productfiber}
     G_{\rho\otimes\tau}
       =\{V\oplus W:V\in G_\rho,\ W\in G_\tau\}.
\end{equation}
For inclusion from right to left, split each product slot in a test
into two slots. For the reverse inclusion let a Gaussian in the
left fiber have marginals $\sigma_1,\sigma_2$. Discarding either
subsystem is an allowed experiment, so
\[
 S(\rho)+S(\tau)=S(\sigma_{12})
   \le S(\sigma_1)+S(\sigma_2)\le S(\rho)+S(\tau).
\]
Thus the Gaussian is a product and both marginal entropies agree
with their targets. Each marginal covariance can be adjoined to
its own fiber since any occurrence can be supplied from a fresh
copy of the product slot by discarding the other subsystem. This
proves \eqref{e:productfiber}.

The point of allowing several choices is that for $V,W\in G_\rho$
we can find $Z\in G_\rho$ with $Z\preceq(V+W)/2$.
Indeed, consider finitely many tests involving a proposed new pair
$(\rho,Z)$ and any old pairs. Supply each new slot with the
equiprobable ensemble of Gaussians of covariances $V,W$, independently
across the new slots. Use the assigned Gaussians in the old slots.
The average output entropies are bounded by the original targets
by compatibility. Take as many new slots as the largest number
needed in any test, include their permutations and apply
Lemma~\ref{lem:family}. The old Gaussian slots remain unchanged by
strict entropy increase under any nonzero covariance increment.
The new slots have a common covariance $Z\preceq(V+W)/2$ with
entropy $S(\rho)$. Compactness of $\mathcal K_\rho$ gives one such
$Z$ for every test simultaneously, so maximality puts it in $G_\rho$.

Minimize $\tr(V_\rho^{-1}V)$ on $G_\rho$. If two distinct matrices
minimized it, strict concavity of Gaussian entropy would give
$s((V+W)/2)>S(\rho)$. Indeed the mixture of the two centered
Gaussians already has strictly greater entropy, and the Gaussian
at its covariance maximizes entropy. The preceding $Z$ would then
be strictly better for the trace objective since $V_\rho^{-1}>0$.
This proves uniqueness. Invariance of the objective under simultaneous
congruence gives equivariance, and its additivity on the two blocks
in \eqref{e:productfiber} gives multiplicativity.

For any closed set of matrices $B$, the minimum over $G_\rho\cap B$
is lower semicontinuous in the moment topology, with the empty
minimum taken as $+\infty$. This follows from closedness of $G$ and
the local bound $V\preceq V_\rho$. Its equality with the unrestricted
minimum is a Borel condition characterizing membership of the unique
minimizer in $B$. The assigned covariance is therefore Borel.
Restoring the first moments gives a Borel state assignment, since
Gaussian states depend continuously in trace norm on these parameters
by energy compactness and their characteristic functions.
\end{proof}

\section{Removing moment assumptions}\label{s:filter}

A trace-norm approximation alone gives the wrong semicontinuity
for lower bounds on a sum of output entropies. For a beam splitter
one can use the photon-number filter on both inputs, as in
\cite{Shunia}, and commute the combined filter through the splitter.
Our outputs can involve squeezing, and no one unitary need produce
them all. We instead write the filter as an average of displacement
\emph{amplitudes}. Under each dilation these displacements factor
across the output and its complement.

\subsection{A common filter for all outputs}

For $0<t<2$ put
\begin{equation}\label{e:filter}
  F_t=\int W(x)\,\gamma_t(\dd x)
          =(1+t/2)^{-d}\left(\frac{1-t/2}{1+t/2}\right)^N ,
       \qquad \rho_t=F_t\rho F_t/r_t,\quad r_t=\Tr F_t\rho F_t .
\end{equation}
Here $\gamma_t$ has covariance $tI$. The operator identity follows
by taking diagonal expectations in every coherent state of
displacement $y$. Both give
$(1+t/2)^{-d}\exp(-t|y|^2/(2+t))$ by Gaussian integration and the
Poisson law, respectively. Such expectations determine the operator
by the number-basis power series in the coherent amplitude and its
conjugate. The filter is a product over input factors, tends strongly
to the identity, and produces finite moments of every order.
Thus $r_t\to1$ and $\rho_t\to\rho$ in trace norm.

Whenever $A=v^T R$ has finite second moment, the displacement rule
gives $\|[A,F_t]\|\le |v|\sqrt t$ on its domain, by integrating
the scalar displacement in the commutator. Hence
$A F_t\sqrt\rho\to A\sqrt\rho$ in Hilbert--Schmidt norm. Means and
variances along such directions converge. For a general
positive semidefinite cost $H$, the expression $\tr HV_\rho$ means
the sum of the variances of the rows of $H^{1/2}R$, and is
$+\infty$ if a required second moment is infinite.

\begin{lemma}\label{lem:filter}
At every fixed quantum output of finite entropy the entropies for
the filtered inputs converge to the original entropy. This includes
the identity operation. For a classical output with density $p$ such
that $\int(-p\log p)_+<\infty$, the differential entropies converge
to $h(p)$, allowing $-\infty$.
\end{lemma}

\begin{proof}
For a quantum channel purify the input and append the vacuum in
the dilation. Regard the joint output vector as a Hilbert--Schmidt
operator $A$ from the conjugate of the complementary space to the
retained space, so the output is $AA^\dagger$. By symplectic
covariance the operator for the \emph{unnormalized} filtered vector
has the form
\[
          A_t=\int U(x) A V(x)\,\gamma_t(\dd x)
\]
with unitaries on the two sides, including the identity on the
purification system. For each $k$ the sum of the first $k$ singular
values is a unitarily invariant norm. Consequently for all $b>0$,
\[
       \sum_l(s_l(A_t)-b)_+
         =\sup_{k\ge0}\left(\sum_{l=1}^k s_l(A_t)-kb\right)
                   \le\sum_l(s_l(A)-b)_+ .
\]
Here $s_l$ denotes the singular values in decreasing order.
Use the increasing convex function
\[
 \phi(u)=
 \begin{cases}
       -u^2\log u^2,&0\le u\le u_0,\\
       4u_0u-u_0^2,&u>u_0 ,
 \end{cases}
 \qquad u_0=e^{-3/2}.
\]
Its affine part is tangent at the inflection point.
Integrating the last inequality against $\dd\phi'(b)$ gives
$\sum_l\phi(s_l(A_t))\le\sum_l\phi(s_l(A))$. The discrepancy
between $\phi(u)$ and $-u^2\log u^2$ vanishes below $u_0$,
so its sum involves a uniformly bounded number of singular values.
It converges by Hilbert--Schmidt convergence. Normalizing the
output divides its unnormalized entropy by $r_t$ and adds
$\log r_t$. This proves the upper limit, and lower semicontinuity
gives convergence.

For a classical measurement with gain $K$ and effect measure $M$,
write $p_t$ for the \emph{unnormalized} filtered output density.
For a ball $B$ the triangle inequality gives
\[
    \left(\int_B p_t\right)^{1/2}
     =\|M(B)^{1/2}F_t\sqrt\rho\|_2
     \le\int\left(\int_{B-Kx}p\right)^{1/2}\gamma_t(\dd x).
\]
Divide by $\sqrt{|B|}$ and shrink the balls. The square roots
of ball averages converge in $L^2$ by $L^1$ convergence of
the averages. Convolution by any probability law is an $L^2$
contraction, so taking a subsequence for almost everywhere
convergence gives
\[
     \sqrt{p_t}\le \nu_t*\sqrt p,\qquad
                 \nu_t=\mathcal N(0,tKK^T),
\]
including a singular $\nu_t$. By Jensen's inequality,
\[
 (-p_t\log p_t)_+\le\phi(\sqrt{p_t})
                      \le \nu_t*\phi(\sqrt p).
\]
The right side converges in $L^1$, since
$\phi(\sqrt p)\le(-p\log p)_++4p$.
As $p_t\to p$ in $L^1$, this implies convergence of the positive
entropy integrals, by taking almost everywhere convergent
subsequences and applying Fatou's lemma to both the integrands and
their differences from the majorants. For the other part use
$p_t\le\nu_t*p$ and the increasing convex function $(u\log u)_+$
when its integral is finite. If the integral is infinite, Fatou's
lemma alone suffices. Normalization gives the claim.
\end{proof}

\subsection{Entropy constraints and entropy penalties}

For a product of arbitrary states define
\begin{equation}\label{e:cost}
    F(\rho)=\sum_j c_j E_j(\rho)+P(\rho),\qquad
    P(\rho)=\tfrac12\sum_i\tr H_i V_{\rho_i},\qquad H_i\succeq0 .
\end{equation}
Set $P(V)=\tfrac12\sum_i\tr H_i V_i$ on covariances.
Use nonnegative weights and omit terms with zero coefficient.
All infima over states below use defined extended-real expressions,
excluding undefined differential entropies and differences of two
positive infinities. We write $f(V)$ as in \eqref{e:weighted} and set
\begin{align}
   G(s)&=\inf_{S(\rho_i)=s_i} F(\rho),\qquad s\in[0,\infty)^k,
                                   \label{e:fixedcost}\\
   C(\lambda)&=\inf_{\rho}
               \left(F(\rho)-\sum_i\lambda_i S(\rho_i)\right),
                                  \qquad\lambda_i\ge0 .
                                   \label{e:slopecost}
\end{align}

\begin{theorem}\label{t:optimal}
The exact values are
\begin{align}
     G(s)&=\inf_{s(V_i)=s_i} f(V),\label{e:fixedGaussian}\\
     C(\lambda)&=\inf_V
              \left(f(V)-\sum_i\lambda_i s(V_i)\right)
             =\inf_{s\ge0}\big(G(s)-\lambda\cdot s\big).
                                  \label{e:slopeGaussian}
\end{align}
The covariances are physical and finite. The function $G$ is convex
and coordinatewise nondecreasing. It is either continuous and finite
on the whole orthant or identically $-\infty$. When $C(\lambda)$ is
finite and all positive-weight output entropies and the penalty
are finite, every positive-weight input has finite entropy.
\end{theorem}

\begin{proof}
First take the Gaussian infimum on the right of
\eqref{e:fixedGaussian}, denoting it temporarily by $G_0$.
It is finite above at every $s$. For monotonicity, cool the
Williamson modes of any input until the desired lower entropy
is reached. This decreases the input covariance. Output Gaussian
entropies are nondecreasing under positive covariance increments,
since such increments are mixtures of displacements.
For convexity take a two-point random tuple of Gaussian inputs
and apply Lemma~\ref{lem:family}. This produces Gaussian inputs
at the averaged entropy vector costing at most the averaged cost.
Taking infima gives convexity, including an infimum of $-\infty$.

If $G_0(s)=-\infty$ at one point, for any $t$ take $u$ strictly
above both vectors coordinatewise and write $u=(s+(2u-s))/2$.
Convexity and monotonicity give $G_0(t)\le G_0(u)=-\infty$.
Otherwise $G_0$ is continuous on the relative interior of each
face. At a point on such a face, projecting any approaching sequence
onto the face decreases its coordinates, giving lower semicontinuity
by monotonicity. Upper semicontinuity follows by perturbing any fixed
Gaussian competitor continuously to the nearby entropies. One can
heat a single mode to increase entropy and cool a positive mode to
decrease it. This proves the continuity assertion.

For finite-energy inputs both lower bounds follow from
Theorem~\ref{t:universal}. For arbitrary inputs it suffices to
consider finite penalties and output terms below $+\infty$. Use
the product filter \eqref{e:filter}. By Lemma~\ref{lem:filter},
$F(\rho_t)\to F(\rho)$, possibly with limit $-\infty$.
At prescribed finite entropies the input entropies converge as
well, so the lower bound by $G_0$ passes to the limit. For
\eqref{e:slopeGaussian}, use lower semicontinuity of each input
entropy in
\[
 F(\rho_t)\ge
      \sum_i\lambda_iS((\rho_i)_t)
       +\inf_V\left(f(V)-\sum_i\lambda_i s(V_i)\right)
\]
when the infimum is finite. This includes an infinite input
entropy. Gaussian inputs give the reverse inequalities, including
whenever the Gaussian infima are $-\infty$.
\end{proof}

As a consequence the finite values can be recovered from the supporting
slopes,
\begin{equation}\label{e:dual}
            G(s)=\sup_{\lambda\ge0}
                         \big(C(\lambda)+\lambda\cdot s\big).
\end{equation}
Indeed extend $G$ to $\R^k$ by applying it to the coordinatewise
positive parts. This gives a continuous convex function, and every
supporting slope is nonnegative.

\section{Finiteness and sharp logarithmic growth}\label{s:rank}

A large covariance eigenvalue can coexist with a very small
one in its conjugate direction. A test of expanding subspaces
alone misses the second contribution to the output determinant.
We now quantify both effects, also in the presence of singular noise.

\subsection{The subspace criteria}

At each input take real subspaces $U_i,L_i$ satisfying
\begin{equation}\label{e:flags}
       J_i L_i\subseteq U_i\subseteq L_i^\perp,\qquad
                              U_i\subseteq\ker H_i .
\end{equation}
We use $L_i$ here for a subspace. Put $U=\bigoplus_i U_i$,
$L=\bigoplus_i L_i$ and
\begin{equation}\label{e:fj}
   F_j(L)=\{w\in\R^{m_j}:Y_j w=0,\ K_j^T w\in L\}.
\end{equation}
Define the difference
\begin{equation}\label{e:gap}
 \Delta(U,L)=
       \sum_j c_j\big(\dim K_j U-\dim F_j(L)\big)
          -\sum_i\lambda_i(\dim U_i-\dim L_i).
\end{equation}

\begin{theorem}\label{t:rank}
The constant $C(\lambda)$ is finite exactly when
$\Delta(U,L)\ge0$ for every choice \eqref{e:flags}. For $G(s)$
the criterion is the same restricted to
\begin{equation}\label{e:fixedflags}
                         U_i=J_iL_i\quad\text{for all }i .
\end{equation}
In particular the latter test is independent of $s$ and of $\lambda$.

In either problem the Gaussian objective is coercive on its
covariance domain exactly when every nonzero test is strict.
In that case a finite Gaussian optimizer exists. More precisely,
let $\delta$ be the least $\Delta$ on the respective nonzero tests,
taking $\delta=+\infty$ if none exist. Denote the Gaussian objective
by $F_*$, namely $f$ at prescribed entropies and
$f-\sum_i\lambda_i s(V_i)$ otherwise. If $\delta$ is finite, then
as $R\to\infty$,
\begin{equation}\label{e:shell}
   \inf_{\max_i\|V_i\|_{\op}=R} F_*(V)
                 =\tfrac12\delta\log R+O(1).
\end{equation}
With $\max_i\|V_i\|_{\op}\le R$ in place of equality, the coefficient
is $\tfrac12\min(0,\delta)$, also for $\delta=+\infty$. For this
upper cutoff the formula is unchanged if arbitrary states of such
covariances are allowed.
\end{theorem}

To see that the minimum defining $\delta$ exists for a nonempty
test set, note that only finitely many integer dimensions can occur.
For purely quantum outputs the prescribed-entropy value is always
finite, as is clear from nonnegativity. In the criterion this is
also visible directly. For $w\in F_j(L)$ the null-noise condition
and \eqref{e:characteristic} give
$J'_jw=K_j J_{\rm in}K_j^T w\in K_j U$.
Since $J'_j$ is invertible, $\dim F_j(L)\le\dim K_j U$.

\subsection{Covariances realizing a pair}

For a quantum covariance of $d$ modes, uniformly on the physical cone,
\begin{equation}\label{e:logdet}
      s(V)=\tfrac12\log\det V+O(d).
\end{equation}
Indeed $g(n)-\log(n+1/2)$ is bounded on $[0,\infty)$.
The corresponding classical formula is exact up to a constant.

Fix a nonzero pair \eqref{e:flags} and decompose each input
orthogonally into $U_i,L_i$ and their joint complement $T_i$.
For $t\ge1$ use
\begin{equation}\label{e:exampleflag}
        V_i=b_i(t\Pi_{U_i}+t^{-1}\Pi_{L_i}+\Pi_{T_i}),
\end{equation}
with orthogonal projections $\Pi$. In the slope problem one can
choose fixed $b_i$ large enough to ensure physicality. Indeed every
nonzero entry of $J_i$ touching $L_i$ pairs it with $U_i$, so the norm
of $V_i^{-1/2}J_i V_i^{-1/2}$ is bounded by a constant times $1/b_i$.
In the prescribed-entropy problem \eqref{e:fixedflags} makes
\eqref{e:exampleflag} a symplectic squeeze of $b_iI$.
Choose $b_i$ by $d_i g(b_i-1/2)=s_i$. The penalty stays bounded.

In the determinant of \eqref{e:covariance} the Cauchy--Binet formula
uses columns from $K_j U$, $K_j L$, $K_j(\bigoplus_i T_i)$ and
$Y_j^{1/2}$, of exponents $1,-1,0,0$ respectively in the squared
minors. More precisely use the images of orthonormal bases for
the subspaces. These columns span the output. The largest exponent
is obtained by extending a basis of the positive columns first
by zero columns and finally by negative ones. The number of
positive columns selected is $\dim K_j U$ and the number of
negative columns required is the codimension of
$K_j L^\perp+\Ran Y_j^{1/2}$, namely $\dim F_j(L)$.
All coefficients are nonnegative and the maximal one is positive.
Together with \eqref{e:logdet} this gives
\[
                F_*(V)=\tfrac12\Delta(U,L)\log t+O(1).
\]
At least one $U_i$ is nonzero. Thus the largest covariance eigenvalue
is a fixed positive multiple of $t$ for all large $t$. This proves
necessity, failure of coercivity at equality and the upper bound
in \eqref{e:shell}.

\subsection{A lower bound along arbitrary escaping sequences}

We prove the uniform lower bound, with $R=\max_i\|V_i\|_{\op}$,
\begin{equation}\label{e:uniformshell}
          F_*(V)\ge\tfrac12\delta\log R+\tfrac12 P(V)-O(1).
\end{equation}
When $\delta=+\infty$ any fixed positive number may take its place.
It suffices to obtain a bound along a subsequence of any proposed
sequence of violations with unbounded deficit. Bounded sets of
physical covariances are relatively compact in the physical cone,
where the objectives are continuous. We may therefore take $R\to\infty$
and pass to convergent orthonormal eigenframes in each input.

Write $e_{ia}$ for the \emph{limiting} eigenvectors and $r_{ia}$ for
the logarithms of the actual eigenvalues along the sequence.
Whenever $e_{ia}^TJ_i e_{ib}\ne0$, the corresponding entries
in the actual frames stay bounded away from zero. The two-coordinate
principal minor of $V_i+\mathrm iJ_i/2$ then gives
$r_{ia}+r_{ib}\ge-C$ uniformly. Choose a common constant $b\ge0$
so that $w_{ia}=r_{ia}+b$ satisfy
\[
          w_{ia}+w_{ib}\ge0
                       \quad\text{if }e_{ia}^T J_i e_{ib}\ne0 .
\]
For $t>0$ use the limiting frame to form
\[
        U_i(t)=\operatorname{span}\{e_{ia}:w_{ia}>t\},\qquad
        L_i(t)=\operatorname{span}\{e_{ia}:w_{ia}<-t\}.
\]
Thus $J_iL_i(t)\subseteq U_i(t)\subseteq L_i(t)^\perp$.
Up to the fixed shift, the input logarithmic determinant is
\begin{equation}\label{e:layerinput}
    \log\det V_i=\int_0^\infty
                 (\dim U_i(t)-\dim L_i(t))\,\dd t-2d_i b .
\end{equation}
Every integrand here is a nonnegative integer. The union of the
nonzero levels has length $\log R+b$ for large $R$, since any low
direction has a high partner.

At output $j$ give the columns $K_{ji}e_{ia}$ weights $w_{ia}$
and the columns of $Y_j^{1/2}$ weight zero. Every basis among these
limiting columns has its actual determinant bounded away from zero
along the tail, simultaneously for this finite list of bases.
Cauchy--Binet gives
\[
        \log\det\left(\sum_i K_{ji}V_i K_{ji}^T+Y_j\right)
                  \ge \max_{\mathcal B}\sum_{a\in\mathcal B}w_a-O(1)
\]
over column bases $\mathcal B$, absorbing the fixed shift.
A greedy basis in decreasing order of weight attains the maximum.
Indeed for each threshold it contains a maximal independent set of
columns above the threshold, and likewise at or above it. Thus its
weight is exactly
\[
       \int_0^\infty
         \big(\dim K_j U(t)-\dim F_j(L(t))\big)\,\dd t .
\]
For the negative part, the number of chosen columns below $-t$
is the codimension of the span at or above $-t$, as in the preceding
subsection. This proves the formula even with dependent noise columns.

There are two possible exceptions to applying the test on a level.
First put
\[
 q=\max\big(\{0\}\cup
             \{w_{ia}:e_{ia}^T H_i e_{ia}>0\}\big).
\]
For $t>q$, every $U_i(t)$ lies in $\ker H_i$. If $q>0$, the
actual direction realizing $q$ has its penalty coefficient bounded
away from zero. Hence $P(V)\ge c e^q-O(1)$ for some $c>0$.
Second, in the fixed-entropy problem \eqref{e:logdet} bounds each
input log determinant, so \eqref{e:layerinput} bounds the total
length of the levels with $\dim U_i(t)>\dim L_i(t)$ for any $i$.
At all remaining levels $U_i(t)=J_i L_i(t)$.

Combine the determinant bounds with \eqref{e:logdet}. In the
fixed-entropy case take $\lambda=0$ in this computation.
On each nonzero level outside the exceptional set the difference
is at least $\delta$. All dimensions are bounded, so for a constant $C$
independent of the index on the subsequence,
\[
         2F_*(V)\ge 2P(V)+\delta(\log R+b)-C(1+q).
\]
The exponential lower bound for $P$ absorbs the last term,
proving \eqref{e:uniformshell}. This excludes any sequence with
unbounded deficit. Together with \eqref{e:exampleflag} and the
compactness of bounded covariance sets it proves all the Gaussian
claims in Theorem~\ref{t:rank}. The upper cutoff is preserved by
Theorem~\ref{t:universal}, so its value is the same for arbitrary
states. This proves the theorem.

\begin{proof}[Proof of Theorem~\ref{t:opening}]
Take one input, $K_j=B_j$, $Y_j=0$, $H=0$ and $\lambda=1$.
Theorems~\ref{t:optimal} and~\ref{t:rank} give exactly the stated
constant, the subspace tests, the strict-case attainment and the
moment-free conclusion.
\end{proof}

Coercivity here concerns Gaussian covariances. For a one-mode vacuum
attenuator of transmissivity $0<\eta<1$, with $H=0$, $\lambda=1$
and $c=2$, every nonzero slope test is strict. Nevertheless the
normalized even superpositions of two opposite coherent states have
zero mean and arbitrarily high energy. In a beam splitter dilation
with vacuum their output vector is a sum of two product vectors.
The retained entropy is at most $\log 2$, while the input is pure.

\section{Exact covariance and entropy constraints}
\label{s:exactcov}

Theorem~\ref{t:universal} also determines the sharp bounds when
every entry of the input covariance is prescribed. The key is that
a unitary arbitrarily close to the identity can change the variance
along one chosen axis by any positive amount, leaving all the other
entries unchanged in an adapted frame. This preserves the whole
spectrum of the state, even for a pure input.

\begin{theorem}\label{t:localorbit}
Let $\rho$ have finite energy. For every real $W\succeq V_\rho$ and
every $\epsilon>0$ there exists a unitary $U$ with
$\|U-I\|_{\op}<\epsilon$ such that $U\rho U^*$ has the same first
moments as $\rho$ and covariance exactly $W$.
Conversely, only such matrices $W$ are attainable for every
$\epsilon>0$.
\end{theorem}
\begin{proof}
Write $\langle\cdot\rangle$ for expectation in $\rho$.
On $d$ modes take a real unit vector $v$ and let
$X=(-Jv)^T R$, so $[R_a,X]=iv_a I$.
For a smooth bounded real function $f$ with bounded derivative,
$U=\exp(-if(X))$ satisfies
\[
                  U^* R U=R+v f'(X).
\]
This identity holds on the common finite-energy form domain.
Indeed, by a passive change of modes $X$ becomes the first position
coordinate, and the assertion follows by differentiation. Put
$g=f'$. To obtain a covariance increment $bvv^T$, $b>0$, it suffices
that
\[
  \langle g(X)\rangle=0,\qquad
  \re\langle R_a g(X)\rangle=0\quad(1\le a\le 2d),\qquad
  \langle g(X)^2\rangle=b .
\]
The middle expression is the real part of the Hilbert--Schmidt
inner product of $R_a\sqrt\rho$ and $g(X)\sqrt\rho$.

For a large integer $n$, use the $2d+2$ functions $\cos(knx)$,
$1\le k\le 2d+2$. Their Gram matrix in the law of $X$ tends to
$I/2$ by the Riemann--Lebesgue lemma, since a position coordinate
has a density. The $2d+1$ homogeneous linear conditions have a
nonzero real solution in this span. Normalize it by the last
condition. The resulting coefficient vectors stay bounded, so
termwise integration gives a primitive with
$\|f\|_\infty=O(\sqrt b/n)$. Hence $\|U-I\|_{\op}$ can be as
small as desired.

Decompose $W-V_\rho$ into rank-one increments and apply this
construction successively, always using the current state. The
distances of the factors from the identity bound that of their
product by their sum. For the converse, norm convergence of the
unitaries gives trace norm convergence of the states. Lower
semicontinuity of every centered directional second moment, with
the common first moments fixed, gives $V_\rho\preceq W$.
\end{proof}

In particular, at fixed first moments and entropy, the trace norm
closure of the states of covariance $W$ consists exactly of the
states of covariance at most $W$ with those first moments and entropy.
Indeed the common energy bound gives entropy continuity, and the
first moments converge by truncation using the second moment bound.
Theorem~\ref{t:localorbit} gives the reverse inclusion.

Fix physical matrices $W_i$ and $0\le s_i\le s(W_i)$.
For $m$ Gaussian experiments define $\mathcal A$ to be the set of
output entropy vectors $(E_j(\rho))_j$ on product inputs with
$V_{\rho_i}=W_i$ and $S(\rho_i)=s_i$. Write $\mathcal B$ for the set
of vectors $(e_j(V))_j$ on Gaussian inputs subject to
\[
             V_i\preceq W_i,\qquad s(V_i)=s_i .
\]
First moments can be fixed arbitrarily.

\begin{corollary}\label{t:exactcov}
We have $\overline{\mathcal A+[0,\infty)^m}=\mathcal B+[0,\infty)^m$.
The infimum of any continuous coordinatewise nondecreasing function
of the output entropies on $\mathcal A$ is its minimum on
$\mathcal B$. For each tuple of Gaussian competitors, one sequence
of inputs satisfying the exact constraints gives convergence of
the output entropy for every fixed Gaussian experiment.
\end{corollary}

\begin{proof}
Theorem~\ref{t:universal} gives the forward inclusion, since
$\mathcal B$ is compact. Apply Theorem~\ref{t:localorbit} on
each input of a Gaussian competitor. The resulting products
converge in trace norm with uniformly bounded energy. Quantum
outputs have the same properties, so their entropies converge.

For a classical output the densities converge in $L^1$ with
uniformly bounded second moments. We give the additional integrability
argument for entropy continuity. A Gaussian measurement of $m'$ real
coordinates is a joint position measurement after adding vacuum
modes and applying a fixed symplectic transformation. Indeed, for
gain $K$ and noise $N'$ factor $2N'-iKJK^T=ZZ^*$ and take
$B=(\re Z,-\operatorname{Im}Z)$, in the order of positions followed
by momenta with
$J=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)$.
Then $BB^T=2N'$ and $BJB^T=-KJK^T$. The rows of $(K,B)$ are
independent on the effective output space and commute, so extend to
a symplectic frame. In the measured modes write the position density
as $p=\sum_k t_k|\varphi_k|^2$ from a spectral decomposition.
The kinetic energy bound gives a uniform bound on
$\sum_k t_k\|\varphi_k\|_{H^1(\R^{m'})}^2$.
Sobolev embedding and the triangle inequality thus bound
$\|p\|_{1+\epsilon}$ uniformly for some $\epsilon>0$.
This controls the tail of $p\log p$ at large values of $p$.
For the other part use
$(-p\log p)_+\le |x|p+e^{-|x|}/e$ and the second moment bound
outside large balls. On a fixed ball, truncation and convergence
in measure now give convergence of the entropy integrals.
This proves $\mathcal B\subseteq\overline{\mathcal A}$.
\end{proof}

For example, send a pure one-mode input of prescribed covariance
$W\succ I/2$ through a beam splitter of transmissivity $0<\eta<1$
with vacuum in the other port. The infimum of the retained entropy
is zero by the vacuum competitor. If it were attained, the two
outgoing modes would form a product state. Their cross covariance,
up to sign, is $\sqrt{\eta(1-\eta)}(W-I/2)$, which is nonzero.

\section{Sharp exponential inequalities for independent inputs}
\label{s:analytic}

The entropy constant also determines a trace inequality. For one
input, Berta, Sutter and Walter \cite[Proposition 3.4, footnote 4]{BST}
asked about removing the moment hypothesis in their geometric
inequalities (17) and (18). The proposition is numbered III.4
in the preprint. De Palma and Trevisan
\cite[Appendix A, (A3)]{DPT} give a balanced exponential inequality
for positive definite tests whose logarithms belong to the respective
adjoint domains. We work with forms, including at singular tests.
For several independent inputs we take the exponential on any one
input after averaging the potential over the others. This retains
the restriction to product states in the entropy problem.

Write $C$ for the sharp lower bound in Theorem~\ref{t:optimal} on
the sum of the weighted output entropies and the covariance penalties
minus $\sum_i\lambda_i S(\rho_i)$.
Terms with zero coefficient in this entropy expression are omitted.
For the trace inequality use the potential
\[
 D_{\rm pot}=\tfrac12\sum_i R_i^T H_i R_i .
\]
Its expectation dominates the covariance penalties and agrees with
them on centered Gaussian inputs. The quadratic terms are sums of
squares, defined by factoring the positive semidefinite matrices $H_i$.

Fix an input $r$. On each other input take a state $\rho_i$ of finite
entropy if $\lambda_i>0$, and any state otherwise.
Let $\mathbb E_{\widehat r}$ denote expectation against their product,
leaving an operator on input $r$. For each output take a density
operator or a bounded probability density $\omega_j$, as appropriate.
Use Schatten or Lebesgue quantities
$\|\omega_j\|_p=(\Tr\omega_j^p)^{1/p}$ or
$(\int\omega_j^p)^{1/p}$ for $0<p<\infty$,
and the operator or essential supremum norm at $p=\infty$.
Require $\|\omega_j\|_{1/c_j}<\infty$, with $1/0=\infty$.
Set
\[
 A_r=\mathbb E_{\widehat r}\left[
 D_{\rm pot}+\sum_j\Phi_j^*(-\log\omega_j)\right].
\]
Take $-\log 0=+\infty$. After adding constants, the summands
are nonnegative. Pull back their bounded spectral truncations
and take the increasing limit of the resulting forms. This defines
a closed form, since a Cauchy sequence in the form norm converges
in each truncated form with the same uniform Cauchy bound.
Use its associated operator on the closure of the form domain
and extend its negative exponentials by zero on the orthogonal
complement. For a lower bounded form $A$ put
\[
 Z_\lambda(A)=
 \begin{cases}
  (\Tr e^{-A/\lambda})^\lambda,&\lambda>0,\\
  \|e^{-A}\|_\infty,&\lambda=0 .
 \end{cases}
\]

\begin{theorem}\label{t:analytic}
For each choice of $r$ we have
\[
 \sup_{\rho_i\ (i\ne r),\ \omega_j}
 \frac{Z_{\lambda_r}(A_r)
        \exp\bigl(\sum_{i\ne r}\lambda_i S(\rho_i)\bigr)}
      {\prod_j\|\omega_j\|_{1/c_j}}
 = e^{-C}.
\]
The supremum is unchanged if all the fixed inputs and tests are
Gaussian. It is finite exactly under the slope criterion of
Theorem~\ref{t:rank}.
\end{theorem}

\begin{proof}
For the upper bound take $C$ finite. Let $v_k$ be any finite
orthonormal family in the form domain, and put
$\rho_r=\sum_k p_k|v_k\rangle\langle v_k|$ for a probability vector
$p$. For the resulting outputs $\eta_j$ the Gibbs inequality gives
\[
 c_j S(\eta_j)\le
 \langle-\log\omega_j\rangle_{\eta_j}+\log\|\omega_j\|_{1/c_j}
\]
at positive weights, with differential entropy for a density.
Indeed, use $\omega_j^{1/c_j}$ normalized to have mass one.
In the classical case the positive entropy part is integrable by
$-x\log x\le -x\log y+y/e$ with $y=\omega_j^{1/c_j}$.
All terms on the right are finite. Thus the entropy lower bound
excludes any negatively infinite term at positive weight.
At weight zero the right side is nonnegative. Consequently
\[
 \lambda_r H(p)-\sum_k p_k A_r[v_k]
 +\sum_{i\ne r}\lambda_i S(\rho_i)
 \le \sum_j\log\|\omega_j\|_{1/c_j}-C ,
\]
where $H(p)=-\sum_k p_k\log p_k$.

For $\lambda_r=0$ use the infimum of the form on unit vectors.
If $\lambda_r>0$, maximizing the first two terms over $p$ gives
$\lambda_r\log\sum_k\exp(-A_r[v_k]/\lambda_r)$.
Any spectral subspace below a finite level must therefore have
finite dimension. Taking its eigenbasis in this estimate and
letting the level increase gives the asserted upper bound.
The zero form domain contributes zero.

For the reverse bound take any centered product Gaussian input
$\bigotimes_i\sigma_i$ and its outputs $\eta_j$.
Freeze $\rho_i=\sigma_i$ for $i\ne r$.
For $c_j>0$ choose $\omega_j$ proportional to $\eta_j^{c_j}$,
which is normalizable and Gaussian. The Gibbs bound is then exact.
For a zero weight take $\omega_j$ proportional to $e^{-\delta N_j}$
on a quantum output, with number operator $N_j$, or to
$e^{-\delta|x|^2}$ on a classical output. The excess in the zero
weight bound tends to zero as $\delta\downarrow0$ for each fixed
Gaussian input. All form expectations at $\sigma_r$ are finite.
By the Gibbs variational inequality, or the spectral infimum at
zero weight,
\[
 \log Z_{\lambda_r}(A_r)
 \ge \lambda_r S(\sigma_r)-\langle A_r\rangle_{\sigma_r}.
\]
The logarithm of the ratio in the theorem is therefore at least
the negative of the entropy objective at this input, up to a term
tending to zero. The Gaussian infimum in Theorem~\ref{t:optimal}
gives the reverse inequality, also when $C=-\infty$.
\end{proof}

For the geometric data of \cite[Proposition 3.4]{BST} the entropy
constant is zero. The finite-energy inequality gives the lower bound
on Gaussian inputs and the vacuum gives equality. Thus both (17)
and (18) hold without the moment assumptions in that proposition.

\section{Parallel uses with entangled inputs}\label{s:parallel}

Let $r=1,\ldots,n$ index possibly different networks with the same
input and output labels. In network $r$, channel $\Phi_j^{(r)}$
acts on $\bigotimes_i A_i^{(r)}$. Combine the networks by taking
\[
     A_i=\bigotimes_r A_i^{(r)},\qquad
     \Phi_j=\bigotimes_r\Phi_j^{(r)}.
\]
Use one output type, quantum or classical, per label $j$. The input
is a product over $i$, but the state in one slot $i$ may be entangled
across all $n$ uses. The entropy at $j$ is the joint output entropy
of these uses. Applying Theorem~\ref{t:universal} directly would
give a Gaussian that could still have correlations across uses.
The following refinement removes these correlations simultaneously.

\begin{theorem}\label{t:parallel}
For a random input tuple as in Lemma~\ref{lem:family}, let $V_{ir}$
denote the covariance of the marginal of $\rho_i$ on $A_i^{(r)}$.
There exist Gaussian covariances $U_{ir}$ with
\begin{align}
   U_{ir}&\preceq\bbE V_{ir},\qquad
     \sum_r s(U_{ir})=\bbE S(\rho_i),\label{e:parallel-input}\\
     \sum_r e_j^{(r)}((U_{ir})_i)&\le
              \bbE S_j\!\left(\Phi_j\!\left(\bigotimes_i\rho_i\right)\right)
                        \quad\text{for every }j .\label{e:parallel-output}
\end{align}
For identical networks there is also a common choice $U_{ir}=U_i$
satisfying the entropy assertions and the averaged bound
$U_i\preceq n^{-1}\sum_r\bbE V_{ir}$.
\end{theorem}

\begin{proof}
We give the changes to Lemmas~\ref{lem:strict} and~\ref{lem:family}.
First add positive input and output noise as there and fix positive
total input entropies $s_i$. Minimize over \emph{block diagonal}
Gaussian competitors with blocks $U_{ir}$, under
$\sum_r s(U_{ir})=s_i$. Use the weighted sum of the left sides in
\eqref{e:parallel-output}, and any strictly positive quadratic
costs $H_{ir}$ on the separate blocks. At a minimum every block
is faithful. For a pure mode one can transfer entropy from a positive
mode in the same input $i$, possibly in another use, by the variation
in Lemma~\ref{lem:strict}. The same multipliers occur at every $r$, giving
\[
      \lambda_i\beta_{ir}=H_{ir}
                +\sum_j c_j (K_{ji}^{(r)})^T
                                \beta_{jr}' K_{ji}^{(r)} .
\]
These are precisely \eqref{e:multipliers} on the combined system
with $H_i=\bigoplus_r H_{ir}$. Indeed all reference inputs and
outputs factor across uses, so all their Gibbs matrices are block
diagonal. The strict support bound \eqref{e:strict} follows for
\emph{arbitrary} states in each slot $i$. Thus the block diagonal
minimizer is unique and it compares to the actual entangled
competitors.

Apply the simplex argument \eqref{e:envelope} to the joint output
entropies and to directional costs on each block. The just proved
support estimate gives \eqref{e:simplex}, with the sum of the
marginal traces on the right. The directional derivatives give all
the required bounds simultaneously. The same trace compactness and
noise limits apply. For identical networks first permute the uses
uniformly at random, with one common permutation in all input slots.
The joint output entropies are unchanged, the marginal covariance
bounds become their averages and the maximizing weights can be made
permutation invariant. Uniqueness makes the blocks identical in
this case.
\end{proof}

\begin{corollary}\label{t:additivity}
Use common output weights $c_j$ and input penalties with
$H_i=\bigoplus_r H_{ir}$. Then
\begin{equation}\label{e:infconvolution}
  G_{\rm par}(s)=
      \inf_{\substack{s^{(r)}\ge0\\ \sum_r s^{(r)}=s}}
                   \sum_r G_r(s^{(r)}),\qquad
    C_{\rm par}(\lambda)=\sum_r C_r(\lambda).
\end{equation}
For $n$ identical networks with identical penalties,
$G_{\rm par}(s)=nG_1(s/n)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{t:optimal} it suffices to test Gaussian inputs.
Equations \eqref{e:parallel-input} and \eqref{e:parallel-output}
give one direction of the first equality, and independent choices
in each use give the other. Subtract the linear entropy term and
take the infimum over $s$ for the second equality. Convexity gives
the identical case.
\end{proof}

\section{Classical capacity of compound Gaussian channels}
\label{s:compound}

A transmitter has to choose a code before it knows which channel
will be used. The channel then stays fixed for the whole transmission.
The receiver also uses one decoder. In this setting a separate
Gaussian optimizer for each channel does not specify a common code.
We show that one pure Gaussian seed and one displacement distribution
suffice.

Let $\mathscr T$ be a nonempty compact family of bosonic Gaussian
channels with fixed input and output mode counts. Compactness refers
to the ordinary topology of the gain, noise and displacement parameters.
Allow an input Hamiltonian $H_{\rm en}=\tfrac12R^T A R$ with $A>0$.
Write $E_0$ for its ground energy. A code of length $n$ and size $M$
uses arbitrary states $\rho_x$ on the $n$ inputs, including entangled
states, and one decoding measurement on the $n$ outputs. We require
\[
 \frac1M\sum_{x=1}^M\Tr\rho_x\sum_{r=1}^n H_{\rm en}^{(r)}
                                             \le nE,\qquad E\ge E_0.
\]
The error probability for equiprobable messages must tend to zero
uniformly over $\Phi\in\mathscr T$, using $\Phi^{\otimes n}$.
Capacity is the supremum of achievable asymptotic rates in nats per
use without feedback or shared entanglement. Write
$e_\Phi(V)=s(K_\Phi V K_\Phi^T+Y_\Phi)$.

\begin{theorem}\label{t:compound}
The classical capacity of the compound family is
\begin{equation}\label{e:compound}
 \max_{\substack{U\ \mathrm{pure\ Gaussian},\ U\preceq V\\
                       \tr AV/2\le E}}
        \ \min_{\Phi\in\mathscr T}
                \big(e_\Phi(V)-e_\Phi(U)\big).
\end{equation}
Here $U$ denotes a pure Gaussian covariance. The same value holds
under a per-codeword mean energy bound and uniform maximal error.
The rates below \eqref{e:compound} are achievable by products of
displacements of a common pure Gaussian state.
\end{theorem}

For one channel this agrees with \cite[Theorem~6]{GA}. For compound
classical-quantum coding under energy constraints, including Gaussian
models with unknown noise, phase or attenuation, see \cite{CNR}.
We will use the finite-alphabet finite-output-dimensional theorem
of \cite[Theorem~1]{BBJN} after a common truncation. The main step
here is a simultaneous converse for arbitrary quantum codewords.

\begin{proof}
For a length-$n$ ensemble let $\bar\rho$ be its average and
$V=n^{-1}\sum_r V_{\bar\rho_r}$ the average covariance of its
one-use marginals. The energy constraint implies $\tr AV/2\le E$.
For any channel, subadditivity, the maximum-entropy property of
Gaussians and concavity of Gaussian entropy in covariance give
\[
      S(\Phi^{\otimes n}\bar\rho)\le n e_\Phi(V).
\]
Concavity follows by mixing centered Gaussians and maximizing at
the resulting covariance. The average of the conditional marginal
covariances is bounded by $V$, by the covariance decomposition
over messages. For any finite subfamily use Theorem~\ref{t:parallel}
with one entangled input slot, the message ensemble and one joint
output per channel. We obtain a common $U\preceq V$ with
\[
      \frac1M\sum_x S(\Phi^{\otimes n}\rho_x)
                                     \ge n e_\Phi(U)
\]
for every channel in that subfamily. One may cool all modes of
$U$ to purity, which only lowers the right side. The pure Gaussian
covariances below $V$ form a compact set. The finite intersection
property gives one $U$ working for the whole family. The Holevo
bound and Fano's inequality \cite{Holevo} now imply the converse.

For achievability, the feasible set in \eqref{e:compound} is compact
and the objective continuous. At $E=E_0$ the harmonic Hamiltonian
has a unique Gaussian ground state by Williamson reduction, and
the capacity is zero. For $E>E_0$ one can approach the maximum with
strict energy slack. Indeed, mix both $U$ and $V$ at the covariance
level with the ground covariance in the same small proportion.
Cool the first resulting covariance to purity. Before cooling the
objective converges uniformly in $\Phi$ to its original value, and
cooling can only increase the differences.

Use the centered pure Gaussian of covariance $U$ displaced according
to a centered Gaussian of covariance $V-U$. The average state has
covariance $V$ and is Gaussian. For every channel the Holevo
information is $e_\Phi(V)-e_\Phi(U)$, since all conditional outputs
are displacements of the same state. Approximate the displacement
by a finite random vector, by truncation and quantization in mean
square. The cost stays strictly below $E$ and the average input
states converge in trace norm by continuity of displacements.
Contraction gives uniform trace-norm convergence at the outputs,
and compactness of $\mathscr T$ gives a uniform bound on their
energies. Entropy continuity on the compact energy set makes the
Holevo approximation uniform. Denote the resulting finite alphabet
by $\mathcal X$ and its distribution by $p$.

Fix a block length $l$ and condition $p^{\otimes l}$ on the event
that the total energy cost of the letters is at most $lE$.
The probability $b_l$ of the discarded event tends to zero by the
law of large numbers. If $\chi_\Phi$ is the one-letter information
and $\chi_\Phi^{\rm good}$ the conditioned information, the chain
rule with the event indicator gives
\[
    l\chi_\Phi\le h_2(b_l)+(1-b_l)\chi_\Phi^{\rm good}
                                  +b_l l\log|\mathcal X| .
\]
Here $h_2$ is binary entropy. Choose $l$ large. Every remaining word
obeys the energy bound, and its alphabet of blocks permits a uniform
loss per use as small as desired.

For this fixed $l$ compress the output to the first $m$ total
number levels and send the discarded mass to a single orthogonal
flag. The resulting Holevo informations of the conditioned alphabet
converge uniformly in the family as $m\to\infty$. Indeed the discarded
mass is uniformly small by the block energy bound, normalized lower
blocks converge in trace norm uniformly, and the entropy of the
flagged states is the binary entropy of the mass plus the retained
probability times the normalized lower-block entropy. The latter
converges uniformly by energy continuity. Apply this argument to
the average and every word in the finite alphabet.

For fixed large $l,m$ the finite-dimensional compound
classical-quantum coding theorem \cite[Theorem~1]{BBJN} provides
a single code at any rate per block below the infimum of these
Holevo informations. Its direct proof gives exponentially small
uniform average error. To obtain maximal error, at $b$ blocks take
a $b^{-2}$-net of the truncated channels in the maximum trace
distance over letters. The net can be chosen within the family
with polynomial size since the ambient dimension is fixed.
The mean over messages of the sum of errors on the net is
exponentially small. Retain the half of the messages with smallest
such sum. Their errors vanish uniformly on the net and change by
at most $O(1/b)$ on the entire family by the product telescoping
bound. Composing the decoder with the fixed truncation gives
a decoder for the original outputs. Concatenation preserves the
cost for each codeword. Padding by fewer than $l$ uses of the
unmodulated seed covers every block length. Taking the approximation
losses to zero proves \eqref{e:compound}.
\end{proof}

\section{Relative entropy with a quantum memory}\label{s:memory}

Give each input $A_i$ a memory $M_i$ of arbitrary dimension and retain
all the memories at each output. We allow entanglement within a pair.
Write
\[
  \gamma=\bigotimes_i\gamma_i,\quad
  \gamma_i=\gamma_{A_iM_i},\quad
  \mu_i=\gamma_{M_i},\quad \mu=\bigotimes_i\mu_i,\quad
  \omega_j=(\Phi_j\otimes\Id_M)(\gamma).
\]
Centering refers to the quadrature means in the marginal on $A_i$.
For a reference covariance $V$ put $P(V)=V-\mathrm iJ/2$,
with $J=0$ on a classical output. This is the matrix with entries
$\Tr R_a\sigma R_b$ for a centered quantum reference $\sigma$.
Write $V_i$ and $W_j$ for the reference covariances at the input
and output in this section. For a continuous measurement with
memory, $D$ denotes the divergence of operator-valued densities,
defined in Section~\ref{s:hybrid-dpi}.

\begin{theorem}\label{t:memory}
With the faithful references of Theorem~\ref{t:contraction},
the inequality
\begin{equation}\label{e:memory}
  \sum_j c_jD(\omega_j\Vert\tau_j\otimes\mu)
  \ \le\ \sum_i\lambda_iD(\gamma_i\Vert\sigma_i\otimes\mu_i)
\end{equation}
holds for all centered product inputs as above if and only if
\begin{equation}\label{e:memory-test}
  \sum_j c_j K_{ji}^T P(W_j)^{-1}K_{ji}
       \ \preceq\ \lambda_i P(V_i)^{-1}\qquad\text{for every }i .
\end{equation}
For unrestricted means one must impose in addition \eqref{e:full}.
In the single-input case \eqref{e:memory-test} suffices for
unrestricted means. To force \eqref{e:memory-test} it suffices to
test a single two-dimensional memory at a time, with the joint
state a mixture of three product states and every system marginal
fixed at its reference.
\end{theorem}

For one channel in a relaxing Gaussian Markov semigroup and its
invariant reference, Liu, Wan and Wu
\cite[Lemma~3.6 and Proposition~3.7]{LWW} obtain the sharp
fixed-time coefficient and use a two-dimensional auxiliary system
for necessity. Here the same perturbation tests the sum over all
outputs. To prove sufficiency we compare the entropy dissipation of
the entire family at each time.

For instance, let a one-mode attenuator of transmissivity $\eta\in(0,1)$
send a thermal reference of occupation $n>0$ to one of occupation
$m>0$. With output weight one the optimal coefficients without and
with a memory are, respectively,
\[
   \eta\frac{\log(1+1/m)}{\log(1+1/n)},\qquad
   \eta\max\left\{\frac{n}{m},\frac{n+1}{m+1}\right\}.
\]
The first ratio is a weighted average of $(n+s)/(m+s)$ for
$0\le s\le1$, with weight $(n+s)^{-1}$. Thus the increase is strict
whenever $n\ne m$. For a vacuum environment, $m=\eta n$ and
the second coefficient equals one.

\subsection{Continuous outcomes with a retained system}
\label{s:hybrid-dpi}

A continuous outcome $x$ with a retained memory has a positive
trace-class density $\rho(x)$ of total trace one. Indeed the trace
measure is absolutely continuous by Section~\ref{s:notation}.
One may restrict to the separable support of the memory marginal.
In a countable basis take derivatives of the matrix entries.
Almost everywhere all finite principal blocks are positive and
the sum of the diagonal entries is the trace density by monotone
convergence. These entries therefore define a trace-class operator.
Its finite compressions converge in integrated trace norm by
dominated convergence.

For positive trace-class operators write $D_+(A\Vert B)$ for the
homogeneous relative entropy, with the correction
$\Tr B-\Tr A$ added to $\Tr A(\log A-\log B)$.
Equivalently, for $a=\Tr A$ and $b=\Tr B$ positive it is
$aD(A/a\Vert B/b)+a\log(a/b)+b-a$, with the usual limiting
conventions at zero. It is nonnegative and lower semicontinuous.
It is also jointly convex. Indeed the divergence of two direct sums
is the sum of their divergences, and discarding the label decreases
it by quantum data processing for the normalized states. Hence
\[
 D_{\rm h}(\rho\Vert\nu)=\int D_+(\rho(x)\Vert\nu(x))\,\dd x
\]
is lower semicontinuous in integrated trace norm by Fatou's lemma
along pointwise convergent subsequences. Take increasing finite
Borel partitions generating the classical coordinate algebra.
Ignore null cells. Let $F_n$ integrate over their cells into a quantum direct sum and
let $J_n$ distribute each block according to the conditional law
of a fixed strictly positive Gaussian density $g$ in that cell.
Then $J_nF_n\rho\to\rho$ in integrated trace norm by approximation
of $\rho/g$ by simple functions from these partitions in $L^1(g)$. Homogeneity and Jensen's
inequality bound $D(F_n\rho\Vert F_n\nu)$ by $D_{\rm h}(\rho\Vert\nu)$,
and redistribution preserves the former divergence. Lower
semicontinuity therefore gives equality in the limit. 

Apply quantum data processing to $F_m\Phi J_n$ (ignoring off-diagonal blocks),
let $n\to\infty$ by lower semicontinuity and then $m\to\infty$.
Thus $D_{\rm h}(\Phi\rho\Vert\Phi\nu)\le D_{\rm h}(\rho\Vert\nu)$
for any normal channel between these systems. Use the identity in
place of partition and redistribution on a purely quantum side.
We write $D$ for this divergence as well.

\subsection{Two-dimensional perturbations}

We first treat quantum outputs. In the doubled ladder coordinates of
Section~\ref{s:four}, $P(V_i)$ and $P(W_j)$ become $D_i^+$ and
$E_j^+$ by congruence. Thus \eqref{e:memory-test} reads
\begin{equation}\label{e:memory-ladder}
  \sum_j c_j C_{ji}^\dagger(E_j^\pm)^{-1} C_{ji}
       \ \preceq\ \lambda_i(D_i^\pm)^{-1}.
\end{equation}
Conjugation followed by exchange of the two halves interchanges the
signs.

Fix one input, omit its index and hold the other inputs at their
references. Denote the resulting Gaussian channels by $\Psi_j$.
For a traceless matrix $X$ of finite number-basis support use
the state
\[
    \begin{pmatrix}
       (1-\epsilon)\sigma&tX\\
       tX^\dagger&\epsilon\sigma
    \end{pmatrix},
    \qquad 0<\epsilon<1 .
\]
Both marginals are fixed. In fact, for $t=s\sqrt{\epsilon(1-\epsilon)}$
and real $s$ sufficiently small this state is the uniform mixture,
over the three cube roots $z$ of unity, of
\[
  \big(\sigma+s(zX+\overline z X^\dagger)\big)
    \otimes |u_z\rangle\langle u_z|,\qquad
  u_z=\sqrt{1-\epsilon}\,|0\rangle+z\sqrt\epsilon\,|1\rangle .
\]
The first factor is positive by finite support.
If $p_l$ are the eigenvalues of
$\sigma$, the coefficient of $t^2$ in its divergence from the product
is
\[
     \sum_{l,k}\frac{|X_{lk}|^2}{\ell((1-\epsilon)p_l,\epsilon p_k)} .
\]
This follows by the divided difference of $\log$ on the finite block.
At each output first compress to finitely many number vectors and
send the discarded probability to a flag, keeping the memory.
Data processing and the same expansion give the corresponding lower
bound with $\Psi_j(X)$ and the eigenvalues of $\tau_j$ on the retained
block. The flag contribution is nonnegative. Divide by
$\log(1/\epsilon)$ and send $\epsilon$ to zero, then exhaust the
output blocks. We obtain
\begin{equation}\label{e:memory-tangent}
  \sum_j c_j\|\tau_j^{-1/2}\Psi_j(X)\|_2^2
                \ \le\ \lambda\|\sigma^{-1/2}X\|_2^2 .
\end{equation}

Put $v_a=\Tr r_a X$. The vectors $\sigma r_a^\dagger$ represent these
coordinates in the inner product $\Tr X^\dagger\sigma^{-1}Y$ and
have Gram matrix $D^+$. Thus the least squared norm at prescribed
$v$ is $v^\dagger(D^+)^{-1}v$. It is realized by
$X=\sum_a((D^+)^{-1}v)_a\sigma r_a^\dagger$.
Its finite number cutoffs have trace zero and converge in this norm.
The output coordinates for each cutoff are $C_j$ times the input
coordinates, by the first-moment formula, extended linearly from
finite-energy states. Bound each term on the left of
\eqref{e:memory-tangent} below by its analogous least norm and pass
to the limit to get \eqref{e:memory-ladder}.

An explicit example shows how far the ordinary bound can fail
even for separable states. Take pure loss with $\eta=1/(b+1)$,
input occupation $n=1/(b-1)$, $\epsilon=1/(1+b^3)$ and
$X=|1\rangle\langle0|$, where $b>4$. The channel sends $X$ to
$\sqrt\eta X$ and the reference occupation to $1/(b^2-1)$.
The ratios of the two diagonal entries joined by $X$ are $b^2$
at the input and $b$ at the output. Hence, writing $p'_0$ for
the output vacuum probability, the ratio of the quadratic
coefficients is
\[
     \eta\frac{p_0\,\ell(b^2,1)}{p'_0\,\ell(b,1)}
         =\frac{b}{2(b+1)}.
\]
This is $b/4$ times the ordinary optimum $2/(b+1)$.
In contrast, for a single input and a classical memory the ordinary
coefficient always suffices. Conditional on each label, apply the
ordinary comparison with unrestricted means and then average the
divergences. In the example the three memory vectors $u_z$ are
nonorthogonal.

\subsection{Dissipation with the memory held fixed}

First take finite-dimensional memories, restricting each to the
support of $\mu_i$. Start each factor at a state of finite number
support, displace it to center it, and mix in a fraction $\delta>0$
of $\sigma_i\otimes\mu_i$. Run the thermal
Ornstein--Uhlenbeck evolutions of Section~\ref{s:dissipation} on
the systems alone. By the Gaussian characteristic functions,
each output with its memories follows its own thermal evolution,
as in \eqref{e:simultaneous}. At every time the input and output
states dominate $\delta\sigma_i\otimes\mu_i$ and
$\delta^{\,k}\tau_j\otimes\mu$, respectively, where $k$ is the
number of inputs.

For any one of these trajectories write $\xi_t$ for its state and
$\chi\otimes\nu$ for its stationary product. Use the defects $q$
and their squared dual norm $Q$ of Section~\ref{s:dissipation}
in the eigenbasis of the \emph{joint} state, with the ladder
operators tensored by the identity. We have
\begin{equation}\label{e:memory-diss}
    -\frac{\mathrm d}{\mathrm dt}D(\xi_t\Vert\chi\otimes\nu)
        =Q(\xi_t),\qquad
    \lim_{t\to\infty} D(\xi_t\Vert\chi\otimes\nu)=0 .
\end{equation}
Indeed, the memory marginal is constant and the mean stays zero.
The Gibbs energy derivative therefore cancels the covariance term
in \eqref{e:entropy-pair}. In eigenvalues $p_l$ of the joint state,
each annihilator $a$ contributes
\begin{equation}\label{e:memory-sum}
   \sum_{l,k}
   \frac{((n+1)p_k-np_l)^2}{\ell(np_l,(n+1)p_k)}\,|a_{lk}|^2 .
\end{equation}

Here are details justifying the differentiation. Set $L=I+N$
on the modes. Each memory matrix entry of the characteristic
function is a finite sum of polynomials times Gaussians with
positive definite real covariance, allowing linear phases. This
class is preserved by products, Gaussian channels and the thermal
evolution. Its time dependence is differentiable in Schwartz space
and it converges there to the stationary characteristic function,
as is seen by letting the gain $e^{-t/2}$ tend to zero.
Inverse Weyl transformation amounts to a partial Fourier transform
and a linear change of variables in the kernel. Hence the same
assertions hold in trace norm with arbitrary powers of $L$ on
both sides, by factoring out $L^{-b}$ with $2b$ larger than the
number of modes and using the Hilbert--Schmidt kernel norm.
The derivative is the thermal generator on these kernels.

By the product lower bound, $0\le H_t=-\log\xi_t\le C L$.
Its matrix elements on finite number vectors are continuous.
Indeed, on each such vector the same lower bound controls
the quadratic form of $\xi_t^{-1}$ uniformly, so the spectral
tail of $-\log\xi_t$ at zero is uniformly integrable.
It follows by finite-rank approximation that
$\Tr Y H_t$ varies continuously for fixed $Y$ with
$L^{1/2}YL^{1/2}$ trace class. The two entropy tangent bounds
with $H_t$ and $H_{t+h}$ now yield
$\frac{\mathrm d}{\mathrm dt}S(\xi_t)=\Tr\dot\xi_t H_t$.
The sums in \eqref{e:entropy-pair} converge absolutely since
$H_t\le CL$ and all number moments are finite. Convergence of
entropy and energy at infinity gives the limit in \eqref{e:memory-diss}.

\subsection{The two endpoint comparisons}

At a fixed time let $T_{ji}$ act on the entire pair $A_iM_i$,
inserting the current states of all other pairs and retaining all
memories. The defect identity \eqref{e:transfer} holds on joint
tests. Its proof applies to a Weyl operator tensored with any
memory matrix, since the memory operators commute with every
ladder operator. Normality then gives the identity on bounded tests.

For centered vectors of output tests define
\[
    (\mathcal L Z)_i
       =\sum_j\sqrt{c_j/\lambda_i}\,
                C_{ji}^\dagger T_{ji}^* Z_j .
\]
Write $p_l$ for the eigenvalues of the state at the relevant port
and $d_a^\pm$ for the diagonal entries of its $D_i^\pm$ or
$E_j^\pm$. The map $\mathcal L$ contracts the sums of squared
norms with either of the two entry weights
\[
             d_a^+p_l,\qquad d_a^-p_k
                  \qquad\text{on }(Z_a)_{lk}.
\]
In fact, for each $i$ the row of matrices
$\big(\sqrt{c_j/\lambda_i}(D_i^\pm)^{1/2}
C_{ji}^\dagger(E_j^\pm)^{-1/2}\big)_j$
is contractive by \eqref{e:memory-ladder}. Apply this row bound
in the left or right state norm and sum over $i$. For each fixed
$j,a$, \eqref{e:bessel} bounds the sum of the resulting squared
norms of $T_{ji}^* Z_{ja}$ by the corresponding norm squared of
$Z_{ja}$, since the pairs are independent.

These two bounds suffice for the logarithmic mean of the weights.
For $a,b,u>0$ one has
\begin{align*}
   (a^{-1}+u b^{-1})^{-1}|z|^2
      &=\inf_{x+y=z}\{a|x|^2+(b/u)|y|^2\},\\
   \ell(a,b)&=\int_0^1\frac{\sin(\pi s)}{\pi}
       \int_0^\infty u^{s-1}(a^{-1}+u b^{-1})^{-1}
                          \,\mathrm du\,\mathrm ds .
\end{align*}
The inner integral with its prefactor is $a^{1-s}b^s$.
For each component the ratio of the two diagonal weights is
$d_a^+/d_a^-$, constant along the diagonal. The minimizing split
therefore preserves centering. Apply the endpoint bounds to the
two parts and integrate. One may start with finite eigenblocks
of tests centered by subtracting a scalar. The minimizing split
preserves this class. Bounded tests follow by approximation in
both state norms, which together control the logarithmic mean.

The resulting norm has weights $\ell(d_a^+p_l,d_a^-p_k)$.
By \eqref{e:transfer} the transpose takes the weighted input
defects $(\sqrt{\lambda_i}q_i)_i$ to the weighted output defects
$(\sqrt{c_j}q'_j)_j$. Centering leaves their dual norms unchanged,
since they vanish on scalars and the diagonal weights in each
component are proportional to $p_l$. Both signs together give
twice $Q$. We conclude that
\[
      \sum_j c_j Q(\omega_j(t))\le\sum_i\lambda_i Q(\gamma_i(t)).
\]
Integrate \eqref{e:memory-diss} to prove \eqref{e:memory}.

\subsection{Removing the approximations}

Discarding the memory and applying Section~\ref{s:notation} shows
that finite divergence on the right forces finite input energy.
For finite memories, normalized number
cutoffs converge in state, means and energy. Recenter by displacements
tending to zero and remove the thermal mixtures. The right side
converges by entropy continuity on energy balls, applied also with
the finite memory, and the left side is lower semicontinuous.
For arbitrary memories compress each to finite rank with a discard
flag. In a common enlarged space the compressed states converge in
trace norm. The right side can only decrease by data processing,
and lower semicontinuity gives the result.

Encode a classical output $Y$ by displacing the positions
of vacuum modes by $tY$, $t>0$. For the ordered positions and
momenta its reference matrix and gain are
\[
   \begin{pmatrix}t^2W_j+I/2&-\mathrm i I/2\\
                   \mathrm i I/2&I/2\end{pmatrix},
   \qquad \binom{tK_{ji}}{0}.
\]
The position Schur complement is $t^2W_j$. Thus
\eqref{e:memory-test} is unchanged. Encoding is a channel, giving
necessity from the quantum case. For sufficiency measure position
after encoding and divide by $t$. The resulting law with its memory
is the original one convolved with noise of covariance $I/(2t^2)$.
For finite memories the matrix entries are integrable densities
by faithfulness of the input reference and absolute continuity
of the reference law. Thus they converge in $L^1$ as $t\to\infty$.
Apply data processing and lower semicontinuity, then approximate
arbitrary memories as above.

Displacing each centered input leaves its memory unchanged.
The divergence increments on the two sides are exactly the
quadratic forms of the means in \eqref{e:full}, since the mutual
information with the memory is invariant under displacement.
This proves sufficiency for unrestricted means, and displacements
of the references give necessity. To see why one input needs
no further condition, stack the matrices $\sqrt{c_j}K_j$ into a
column $K$. Then \eqref{e:memory-test} is equivalent to
$K P(V) K^T\preceq\lambda\bigoplus_j P(W_j)$.
Interpolating linearly with its complex conjugate gives the same
comparison with $P_s(V)=V-\mathrm i(1-2s)J/2$ for $0\le s\le1$.
Return to the inverse form and integrate over $s$. In Williamson
coordinates $\int_0^1P_s(V)^{-1}\,\mathrm ds=\beta_V$ by the
scalar formula $\int_0^1(n+s)^{-1}\,\mathrm ds=\log(1+1/n)$.
The identity is covariant under symplectic changes of coordinates
and gives $W^{-1}$ on classical outputs. This yields \eqref{e:full}.

\subsection{A separable Gaussian test with one memory mode}

The sharp criterion is already visible in arbitrarily weak Gaussian
correlations. This provides a second way of recovering the matrix,
with a nearly vacant oscillator in place of the two-level system.

\begin{corollary}\label{t:memory-gaussian}
For any $\epsilon>0$, it suffices in the centered assertion of
Theorem~\ref{t:memory} to test a single memory mode at a time, with
all system marginals fixed at their references. The joint state of
the selected system and its memory may be restricted to separable
Gaussian states with thermal memory of occupation below $\epsilon$.
\end{corollary}

\begin{proof}
As before, encoding reduces necessity to quantum outputs.
Let $P_s(V)=V-\mathrm i(1-2s)J/2$. For a covariance on $d$ modes,
\[
   s(V)=d+\tfrac12\int_0^1\log\det P_u(V)\,\mathrm du .
\]
Indeed, a Williamson block contributes
$(n+u)(n+1-u)$ to the determinant and
$\int_0^1\log(n+u)\,\mathrm du=g(n)-1$.

Fix one input of covariance $V$ and a memory of covariance
$W=(m+1/2)I_2$ with $0<m<\epsilon$. Use the centered Gaussian with
covariance
\[
   \begin{pmatrix}V&tZ\\tZ^T&W\end{pmatrix},
\]
where $Z$ is any real matrix with two columns. This state is separable
for small $t$. Subtract a small $\delta I$ from both diagonal blocks
while retaining physical covariances, then displace the resulting
product with classical Gaussian covariance having diagonal blocks
$\delta I$ and cross block $tZ$.

The divergence from the product of the marginals is mutual information.
By the determinant formula and a Schur complement, its coefficient
of $t^2$ is
\[
   \tfrac12\int_0^1\tr\!\left(P_u(W)^{-1}
                    Z^T P_u(V)^{-1}Z\right)\,\mathrm du
        =\int_0^1\frac{v^\dagger P_u(V)^{-1}v}{m+u}\,\mathrm du ,
   \qquad v=Z(1,-\mathrm i)^T/\sqrt2 .
\]
The two conjugate eigenvectors of $P_u(W)$ give equal integrals
under $u\mapsto1-u$. All expansions are uniform in $u$ at fixed
$m>0$ by faithfulness. Divide by $\log(1/m)$ and let $m\downarrow0$.
The limit is $v^\dagger P(V)^{-1}v$ by continuity. At output $j$
the same argument replaces $V$ by $W_j$ and $v$ by $K_{ji}v$.
Since $v$ is arbitrary, \eqref{e:memory-test} follows.
\end{proof}

\subsection{Conditionally independent inputs with a common memory}

Let $A=A_1\cdots A_k$ and let $M$ now be a single memory.
For finite-energy inputs define $S(B|M)=S(B)-I(B:M)$ for any
subcollection $B$ of the inputs, where $I(B:M)$ is the divergence
from the product of the marginals. This is finite since
$I(B:M)\le 2S(B)$. We say that the inputs are conditionally
independent given $M$ if
\begin{equation}\label{e:memory-markov}
             S(A|M)=\sum_i S(A_i|M).
\end{equation}

\begin{corollary}\label{t:memory-markov}
For all states $\rho_{AM}$ satisfying \eqref{e:memory-markov},
\[
  \sum_j c_j D\big((\Phi_j\otimes\Id_M)\rho_{AM}
                   \Vert\tau_j\otimes\rho_M\big)
  \ \le\ \sum_i\lambda_i D(\rho_{A_iM}\Vert\sigma_i\otimes\rho_M)
\]
holds exactly under \eqref{e:memory-test} and \eqref{e:full}.
Both conditions remain necessary even when every $A_i$ is centered.
\end{corollary}

\begin{proof}
The independent pairs above satisfy \eqref{e:memory-markov}.
For \eqref{e:full}, let $M$ record an equiprobable sign. In each
branch displace the reference factors by arbitrary vectors times
that common sign. Every input is centered after averaging, and the
divergences are the averages of the two displacement costs.

For sufficiency we give the decomposition argument also for
infinite-dimensional $M$. Split $A$ into $B=A_1$ and $C=A_2\cdots A_k$.
By strong subadditivity, \eqref{e:memory-markov} forces
$I(B:C|M)=0$ and the corresponding equality for $C$.
As in the finite-dimensional structure theorem
\cite[Theorem~6]{HJPW}, we claim that on the support of $\rho_M$
\begin{equation}\label{e:memory-split}
 M=\bigoplus_x L_x\otimes R_x,\qquad
 \rho_{BMC}=\bigoplus_x p_x\,\rho^x_{B L_x}\otimes\rho^x_{R_x C}.
\end{equation}

Indeed, by \cite[Proposition~13]{Shirokov} there is a recovery
channel $\mathcal R:M\to MC$ taking $\rho_{BM}$ to $\rho_{BMC}$
with the identity on $B$. Restrict to the separable support of the
faithful memory marginal, which is preserved after discarding $C$.
Set $\Psi=\Tr_C\circ\mathcal R$. The fixed observables of $\Psi^*$
form a von Neumann algebra $\mathcal A$. For each fixed $X$,
the Schwarz inequality for $X$ and $X^\dagger$ is an equality
by invariance and faithfulness of $\rho_M$. Thus these elements
are in the multiplicative domain. A pointwise ultraweak cluster
point $E$ of the Ces\`aro averages of the powers of $\Psi^*$ is
a conditional expectation onto $\mathcal A$. It preserves $\rho_M$,
so it is normal by monotone convergence and faithfulness.

For clarity, $\mathcal A$ is atomic. Given a nonzero projection
$p\in\mathcal A$, choose a unit vector $u$ in its range and put
$q=|u\rangle\langle u|$. Some spectral projection
$e=1_{[\delta,\infty)}(E(q))\le p$ is nonzero for $\delta>0$.
Every nonzero subprojection $f\le e$ in $\mathcal A$ satisfies
\[
    \delta f\le f E(q)f=E(fqf)\le\|fu\|^2 f.
\]
At most $1/\delta$ such subprojections can be mutually orthogonal,
so $p$ dominates a minimal projection. The atomic decomposition
therefore gives
$\mathcal A=\bigoplus_x\mathcal B(L_x)\otimes I_{R_x}$
on a countable sum of tensor products.
By bimodularity, $E$ kills off-diagonal blocks and takes a fixed
normal state on $R_x$ in each diagonal block. Since every slice of
$\rho_{BM}$ on $B$ is invariant under $\Psi$ and hence under the
preadjoint of $E$, $\rho_{BM}$ has the form
$\bigoplus_x p_x\rho^x_{B L_x}\otimes\nu^x_{R_x}$.
Finally, $\mathcal R^*(X\otimes I_C)=X$ for $X\in\mathcal A$.
These observables again lie in the multiplicative domain, so
recovery acts in each block by the identity on $L_x$ and a channel
from $R_x$ to $R_x C$. This proves \eqref{e:memory-split}.

Conditional entropies for the systems in $C$ are averages of their
branch values given $R_x$. This follows by expanding mutual
information over the orthogonal blocks, even if the entropy of
the label is infinite. Thus the nonnegative deficit for $C$
vanishes in every positive-weight branch. Iteration gives
conditionally on a countable label a product of pairs as in
Theorem~\ref{t:memory}. Apply it within each branch with unrestricted
means. The divergences in the assertion are the corresponding
averages, since the same label probabilities occur in both arguments
and unused memory factors cancel.
\end{proof}

\section{Joint classical and quantum inputs and outputs}\label{s:hybrid}

An operation may record a real measurement and retain a quantum
system in the same experiment. Conversely, a classical vector may
control the displacement of a quantum input that is correlated with
it. We show that the same replacement principle covers both cases.

A hybrid system consists of a real vector $X\in\R^d$ and $m$ modes
$A$. Either $d$ or $m$ may vanish. We omit trivial slots with
$d=m=0$. Use a density
$\rho(x)=p(x)\rho_{A|x}$, integrable in trace norm, and put
\[
      S_{\rm h}(\rho)=h(p)+\int p(x)S(\rho_{A|x})\,\dd x,
                \qquad J_{\rm h}=0_d\oplus J_A .
\]
Use finite second moments and finite $h(p)$ on inputs. A hybrid
Gaussian channel acts on the joint characteristic function as in
\eqref{e:characteristic} with the corresponding commutator matrices,
allowing translations. We consider normal channels on these systems
and use effective coordinates for the classical part. For the general
framework see \cite{DW}. We use the divergence and data processing
argument of Section~\ref{s:hybrid-dpi}. All indicated outputs have
finite entropy.
Indeed the input has finite divergence to a nondegenerate Gaussian
law times a faithful thermal state. Data processing to the classical
part of the output gives finite differential entropy by comparison to
a nondegenerate Gaussian law, and the average conditional quantum
entropy is bounded by the thermal energy bound.

\begin{theorem}\label{t:hybrid}
Theorems~\ref{t:universal} and~\ref{t:equivariance} hold for hybrid
systems with $S_{\rm h}$ and all hybrid Gaussian channels.
Equivariance holds for invertible Gaussian changes of variables
preserving the commutator. Measurability is for the integrated trace
norm. The simultaneous comparisons include the purely classical and
purely quantum systems in the same assignment.
\end{theorem}

For example, to every classical random vector $X$ of the indicated
class one can assign a positive matrix $U_X\preceq\Cov(X)$ with
$\det(2\pi e U_X)=e^{2h(X)}$. For arbitrary independent $X_i$,
every surjective block row $(B_1\ \cdots\ B_k)$ satisfies
\[
 h\left(\sum_i B_i X_i\right)
      \ge \tfrac12\log\det\left(2\pi e\sum_i B_i U_{X_i} B_i^T\right).
\]
The choice of $U_X$ commutes with invertible affine changes of
variable and takes independent products to direct sums.

\subsection{The entropy cost of encoding real coordinates}

For a hybrid Gaussian covariance $V$ we have
\begin{equation}\label{e:hybrid-logdet}
 s_{\rm h}(V)=\tfrac d2\log(2\pi e)+m+
       \tfrac12\int_0^1\log\det\big(V+\mathrm i(u-1/2)J_{\rm h}\big)
                                                       \,\dd u .
\end{equation}
Indeed the classical covariance block is positive definite. Its
Schur complement is the quantum covariance conditional on $X$.
Use the Gaussian entropy integral in the proof of
Corollary~\ref{t:memory-gaussian} on that block. Conversely any
$V>0$ with $V+\mathrm iJ_{\rm h}/2\succeq0$ gives this Gaussian
by a classical normal law and conditional displacements. For any
such pair of covariance and commutator matrices, the matrix inside
the integral is between $2\min(u,1-u)V$ and $2V$ in the Hermitian
order, by interpolation with the two endpoints. In particular
the integral is continuous when both matrices vary with a positive
definite limiting covariance. It increases strictly under any
nonzero positive covariance increment.

Encode $X$ by displacing the positions of $d$ vacuum modes by $tX$,
retaining $A$. Denote this channel by $\mathcal E_t$.
The decoding $\mathcal D_t$ measures the positions and divides by
$t$, so $\mathcal D_t\mathcal E_t$ adds independent classical
Gaussian noise $I/(2t^2)$. In this section the calligraphic letters
refer to these two channels. We claim
\begin{equation}\label{e:offset}
     S(\mathcal E_t\rho)=d\log t+b_d+S_{\rm h}(\rho)+o(1),
                  \qquad b_d=\tfrac d2\log\frac{e}{4\pi}.
\end{equation}
For Gaussians, scale the new positions by $1/t$ in the determinant
integral. This subtracts $d\log t$ from the entropy formula.
In the order of rescaled positions, old modes and new momenta
the covariance tends to $V\oplus I_d/2$ and the commutator to
$J_{\rm h}\oplus0_d$. Thus the constant is
$d-\tfrac d2\log2-\tfrac d2\log(2\pi e)=b_d$.
The argument also works along convergent Gaussian covariances
of positive definite limit.

For a general input choose a reference $\nu=g_X\otimes\tau$, where
$g_X$ is Gaussian matching the classical mean and covariance and
$\tau$ is faithful thermal. The encoded divergence tends to
$D(\rho\Vert\nu)$ by data processing before and after encoding,
since classical convolution approximates the identity in integrated
trace norm. The exact identity
\[
     S(\mathcal E_t\rho)
       = S(\mathcal E_t g_X)+\Tr\rho_A(-\log\tau)
                           -D(\mathcal E_t\rho\Vert\mathcal E_t\nu)
\]
uses the encoding of the classical coordinates only in its first
term. It holds because the classical moments match and the encoded
reference logarithm is quadratic. This proves \eqref{e:offset}.
If the input varies with $t$ and converges in integrated trace norm
and first and second moments, the same proof with matching references
gives the upper limit bound in \eqref{e:offset} by lower
semicontinuity after decoding.

\subsection{A finite comparison and its limit}

\begin{proof}[Proof of Theorem~\ref{t:hybrid}]
We first prove Lemma~\ref{lem:family} for hybrid inputs, for any
finite-support ensemble of tuples. This is all that is needed for
the selection argument. Encode all input slots by $\mathcal E_t$.
Apply the quantum lemma to the channels
\[
   \mathcal E_t^{\rm out}\circ\Phi_j\circ
                     \bigotimes_i\mathcal D_t^{(i)} ,
\]
including the corresponding tests for the identity on each hybrid
slot. These are Gaussian channels on quantum systems by the
characteristic function formula. The resulting quantum Gaussian
competitors can be taken centered. Let $B_t$ be their covariance on
one slot, rescaled on its new positions by $1/t$ as above. If $W$
is the mean of the original conditional covariances on this slot,
then
\[
         B_t\preceq
           \big(W+\diag(I_d/(2t^2),0_{2m})\big)\oplus I_d/2 .
\]
The rescaled matrices have a convergent subsequence simultaneously
on all slots. Their limits are positive definite. Indeed the quantum
entropy of each competitor minus $d\log t$ tends by
\eqref{e:offset} to $\bbE S_{\rm h}(\rho_i)+b_d$, whereas
\eqref{e:logdet} bounds it above by
$\tfrac12\log\det B_t+O(1)$.

Write $B$ for the limit and $U$ for its restriction to the
rescaled positions and original modes. The decoded competitors are
Gaussian with covariances tending to $U\preceq W$.
Using \eqref{e:hybrid-logdet} with rescaled commutators gives
\begin{align*}
   \bbE S_{\rm h}(\rho_i)+b_d
       &=s_{\rm h}(B)-d\log(2\pi)\\
       &\le s_{\rm h}(U)+\tfrac d2\log(\pi e)-d\log(2\pi)
        =s_{\rm h}(U)+b_d .
\end{align*}
Here both added coordinate lists are classical in $B$. The
inequality is subadditivity for the extra momenta, of covariance
at most $I_d/2$, or follows by the block determinant bound in
\eqref{e:hybrid-logdet}.

At each test the decoded original inputs converge in integrated
trace norm and moments to their original values, so the same holds
after the fixed channel. Subtract the encoding constant for this
output from the comparison and use \eqref{e:offset}, with its upper
limit version on the original side and the Gaussian limit on the
other. This gives all the required entropy inequalities. The identity
tests force $s_{\rm h}(U)\le\bbE S_{\rm h}(\rho_i)$, hence equality.
Permutation invariance is preserved in the limit.

For the compactness argument in Section~\ref{s:universal-proof},
the matrices $U\preceq W$ of prescribed finite hybrid entropy are
bounded away from singularity by \eqref{e:hybrid-logdet}. This gives
the simultaneous assignment. For the refinement in
Section~\ref{s:equivariance} use the topology recording also the
input entropy. Its Borel sets still coincide with those of the
integrated trace norm, by the reference divergence formula.
Hybrid output entropy is upper semicontinuous under convergence
of states and moments by the same formula with a fixed
Gaussian-times-thermal reference. Thus closure preserves
compatibility. The product argument uses equality in subadditivity,
equivalently zero divergence from the product. The midpoint argument
uses only finite ensembles and strict concavity of Gaussian entropy,
which follows from \eqref{e:hybrid-logdet}.

Finally an invertible affine transformation preserving the
commutator acts on the classical coordinates by an invertible affine
map, say with linear part $A$, and on the quantum variables by a
symplectic map and a displacement depending affinely on the classical
coordinates. This follows by writing the transformation in blocks
in the commutator identity. The entropy shifts by $\log|\det A|$
on both sides. Thus the compatible-set argument and the unique
trace minimization apply unchanged. Hybrid Gaussians depend
continuously in integrated trace norm on their means and
nonsingular covariances, by conditioning on the classical part,
pointwise quantum continuity and $L^1$ convergence of the classical
densities. This completes the Borel selection.
\end{proof}

\Needspace{9\baselineskip}
\section*{Acknowledgment}

I asked that the search for a new problem give priority to precise
questions raised in research lectures. I also encouraged the transfer
of methods between problems and the pursuit of results covering full
parameter ranges. Here this led from the fixed-entropy question for
position and momentum to the unbalanced problem on symplectic
marginals and then to simultaneous replacement for arbitrary Gaussian
operations. Astra, an AI assistant from OpenAI, located the formulation
in Walter's lecture, developed the proofs and applications, checked
the mathematical arguments in separate passes and drafted this
manuscript. The proofs are mathematical arguments without formal
verification.

\end{document}